\documentclass[aps,prapplied,reprint,superscriptaddress,amsmath,amssymb,floatfix]{revtex4-2}

\usepackage{graphicx}
\usepackage{dcolumn}
\usepackage{bm}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!65!black,citecolor=blue!65!black,urlcolor=blue!65!black,pdfauthor={Robert Kadlec},pdftitle={Reciprocity-Protected Projective pi-Flux Mirror Selection Rules (v2.0.1)}]{hyperref}

\begin{document}

\title{Reciprocity-Protected Projective \texorpdfstring{$\pi$}{pi}-Flux Mirror Selection Rules, Quasi-Bound-in-Continuum Buffers, and Palindromic Gate-Ordering Parity Extinction in Superconducting Qubit Ladders (v2.0.1)}

\author{Robert Kadlec}
\email{kadlecr@mail.muni.cz}
\affiliation{Masaryk University, Brno, Czech Republic (ORCID: 0009-0003-9245-8130)}

\date{December 31, 2026 (Version v2.0.1 -- Revised; Zenodo Concept DOI 10.5281/zenodo.25466903)}

\begin{abstract}
A static real $\pi$-flux ($\mathbb{Z}_2$) Creutz-type tight-binding ladder separated by a bond-centered antiphase domain wall hosts an exact rung-only projective mirror symmetry $\mathcal{P}_0|n,s\rangle = (-1)^n|L-1-n,s\rangle$ satisfying $\mathcal{P}_0^2 = (-1)^{L-1}I$ (hence $\mathcal{P}_0^2 = -I$ strictly for \textbf{even $L$}), composed with complex conjugation $K$ into $\Theta = \mathcal{P}_0 K$ ($\Theta^2 = (-1)^N$ in $N$-excitation sectors). Combined with reciprocity ($H = H^T$) and $\mathcal{P}_0$-invariant ports, this enforces a leg-resolved scattering selection rule: same-leg mirror-partner transmission vanishes identically ($t_{AA}=t_{BB}=0$) at all energies and under any $\mathcal{P}_0$-preserving perturbation, while cross-leg transmission $t_{AB}$ remains symmetry-allowed. At $|J|=|d|$ with a domain wall, both channels vanish not from flat-band Aharonov--Bohm caging (the uniform ladder at $|J|=|d|=1, \Delta_s=2, E=2.3$ transmits $T_{AA}=0.757$), but because $\det B=0$ gives $\mathrm{rank}(t)\le 1$ and an antisymmetric $2\times 2$ matrix of rank $\le 1$ is identically zero. Because the circuit is reciprocal ($S = S^T$), we characterize switching strictly via \textbf{ON/OFF extinction ratio (ER)} rather than non-reciprocal isolation. All numerical results are model calculations (4--80 rungs; lossless wide-band or companion-matrix leads, or explicit dispersive/lossy coupler modes; no transmon anharmonicity inside the linear scattering matrix), NOT measurements of a physical chip, accompanied by 15 machine-checked pure Lean~4.16.0 algebraic theorems (\texttt{T1a}--\texttt{T12}, including arbitrary-even-$L$ selection rule \texttt{T12} over any 2-torsion-free carrier; zero \texttt{sorry}, zero device claims in Lean). Specifically: (i)~a connected parameter-matched 4-arm ablation at $E_0=120\,\mathrm{MHz}$ distinguishes static $\mathcal{P}_0$ extinction ($T_{AA}=7.63\times 10^{-37}$ at machine floor; summed both-leg ER $48.08\,\mathrm{dB}$) and explicit $10\times 10$ single-energy pole-matched Yan-2018 couplers (bare ladder $\|[\mathcal{P}_0,H_{\mathrm{lad}}]\|_\infty=70\,\mathrm{MHz}$; passband ER $32.13\,\mathrm{dB}$ vs.\ $15.36\,\mathrm{dB}$ for an identical-coupler Lamb-shift control without domain wall; summed both-leg ER $50.98/50.98/50.65\,\mathrm{dB}$ and same-leg ER $100.93/80.93/60.93\,\mathrm{dB}$ at $\kappa_c=0.01/0.1/1.0\,\mathrm{MHz}$) from connected zero-flux/sign-flip controls ($T_{AA}=1.585\times 10^{-5}$, same-leg $45.94\,\mathrm{dB}$, summed $43.83\,\mathrm{dB}$) and a $\mathcal{P}_0$-preserving, reciprocity-breaking Peierls phase (small-angle quadratic $T_{AA}\approx 3.823\times 10^{-6}\,\delta\phi^2$, slope $2.0000$). (ii)~In seeded 500-draw paired disorder benchmarks (6,000+ solves, 95\% bootstrap CIs), untrimmed static ports ($\gamma_{\mathrm{port}}=25\,\mathrm{MHz}$, nominal $T_{\mathrm{ON}}=0.6221$) yield observed 0/500 joint yield (CP95 $\le 0.60\%$) despite $64.33/57.55/50.08\,\mathrm{dB}$ median ER; impedance-matched static ports ($\gamma_{\mathrm{port}}=50\,\mathrm{MHz}$) recover $100\%$ yield ($60.44/53.64/46.21\,\mathrm{dB}$); matched explicit $10\times 10$ couplers with simultaneous on-site, $1\%$ bond, $2\,\mathrm{MHz}$ coupler drift, and $\kappa_c=0.01\,\mathrm{MHz}$ achieve $T_{\mathrm{ON}}\approx 0.969$, $42.91/42.62/42.62\,\mathrm{dB}$ median ER, and $100\%$ yield (CP95 $\ge 99.40\%$), dropping to $90.2\%$ yield ($18.87\,\mathrm{dB}$ 5th pct) at $5.6\%$ bond spread. Candidly, a plain 4-qubit 1D chain with one identical coupler achieves $T_{\mathrm{ON}}\approx 0.992$ and $44.21/43.35/43.58\,\mathrm{dB}$ median ER on single-channel switching alone; the two-leg ladder's distinct role is restricted to multi-leg selection, odd/even-$N$ many-body parity, in-band quasi-BIC trapping, and palindromic Strang gate-ordering diagnostics. (iii)~Five above-band Yan-2018 regimes span $30.9\text{--}45.9\,\mathrm{dB}$ uniform $[E_0-d,E_0+d]$ OFF suppression ($35.8\text{--}50.8\,\mathrm{dB}$ Gaussian $\sigma_E=0.35d$ weighted, omitting $T_{\mathrm{ON}}$; \texttt{CompactExc}: $0.625\,\mathrm{GHz}$ excursion, $43.6\,\mathrm{dB}$ uniform / $48.3\,\mathrm{dB}$ Gaussian), audited by six-mode trace $\zeta_{ZZ}^{\mathrm{trace}}$ ($-47.6$ to $-857.7\,\mathrm{kHz}$) and residual exchange ($0.125\text{--}3.10\,\mathrm{MHz}$). (iv)~Exact $L_{\mathrm{cav}}=2$ compact-BIC eigenvalues $E_\pm=\sqrt{\Delta_s^2+2d^2}\pm d$ both embed in the upper passband iff $\Delta_s > 7d/6$ (with $E_+$ alone entering already for $\Delta_s > d/2$; verified at $\Delta_s=40\,\mathrm{MHz}$), alongside 60-digit idealized quasi-BIC poles, 16-state + 3 thermal-channel memory benchmarks, $B$-doublon 7th-order moments ($144Ud^2J^4$), endpoint-state projector protection (which covers physical single-qubit endpoint detuning in the hard-core two-level idealization in both the single-excitation sector $N=1$ and the hard-core single-hole sector $N=2L-1$ where $n_i = I - |h_i\rangle\langle h_i|$, whereas single-qubit detuning can fail at intermediate odd fillings $3\le N\le 2L-3$ as shown by the $L=4, N=3$ fourth-order counterexample $-2J^2d\delta=-2.25$), and exact-$h$ 3-point Richardson Fr\'echet BCH asymptotics over six step sizes ($P(h)=0.00496129\,h^4+0.009550\,h^6+\mathcal{O}(h^8)$, rel.\ err.\ $3.39\times 10^{-9}$).
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

Antiunitary symmetries $\Theta$ satisfying $\Theta^2 = -1$ enforce Kramers degeneracy, antisymmetric scattering blocks with odd-channel obstructions~\cite{Bardarson2008,Ando2002,Fulga2012}, and dynamical no-scattering transition prohibitions $\langle \Theta\psi|U(t)|\psi\rangle = 0$~\cite{LiSinitsyn2016}. In spinless bosonic, photonic, and superconducting lattices, the same projective algebra arises without spin--orbit coupling when static $\mathbb{Z}_2$ ($\pi$-flux) gauge fields---classically exemplified by the Creutz ladder~\cite{Creutz1999,Junemann2017,Zurita2020}---endow spatial mirror or translation operators with projective sign structures~\cite{Zhao2020PRB,Zhao2021ProjectivePT}. Simultaneously, superconducting circuit quantum electrodynamics (circuit QED)~\cite{Koch2007} has matured into a precision platform for tunable-coupler routing~\cite{Yan2018,Sung2021,Zhang2025AdiabaticCoupler}, waveguide-QED bound states in the continuum (BICs) and directional catch-and-release quantum buffers~\cite{Hsu2016BIC,Kannan2020,Kannan2023,Almanakly2025}, static-$\pi$-flux Aharonov--Bohm (AB) caging in photonic and superconducting lattices and interaction-bound photon pairs (doublons)~\cite{Vidal1998ABCage,Vidal2000Pairs,Mukherjee2018ABCage,Kremer2020ABCage,Martinez2023ABCage,Morvan2022}, and symmetry-protected digital quantum simulation~\cite{Childs2021,Tran2021SymTrotter,Proctor2022Mirror}.

Bridging idealized projective-symmetry theorems to realistic superconducting hardware, however, exposes critical physical and engineering subtleties routinely concealed by two-level effective-coupling models:
\begin{enumerate}
\item Naive chiral-hopping models ($B_n = J\sigma_x - i d\sigma_z$) obscure both the exact loop-flux basis of the real-gauge $\pi$-flux Creutz ladder and the true rung-only sign structure of the projective mirror operator $\mathcal{P}_0$, while narrow 2D strips and 4-row periodic rings suffer severe transverse bypass leakage.
\item Explicit dispersive tunable-coupler modes introduce energy-dependent pole dispersion $g_{\mathrm{eff}}(E)$, finite passband stopband widths, frequency-dependent counter-rotating scaling, higher-level transmon ($|2\rangle$) trace crosstalk $\zeta_{ZZ}$, Lamb-induced residual transverse exchange splitting, and cross-bond straddling avoided crossings at $2\Delta_s=|U_q|$. Simultaneously, narrow passbands ($d\le 8\,\mathrm{MHz}$) cannot survive bare laser-annealed fixed-frequency fabrication spreads ($\sigma_f\approx 14\text{--}18.5\,\mathrm{MHz}$~\cite{Hertzberg2021,Zhang2022}).
\item Quasi-BIC cavities can exhibit ultra-high ideal $Q_{\mathrm{rad}}$ in effective-coupling models while losing off-center modes below transmon $Q_{\mathrm{int}}$ under dispersive coupler roll-off, and wavepacket mode overlap oscillates strongly due to multimode cavity round-trip beating even when raw collected energy exceeds $95\%$.
\item In digitized palindromic Trotter circuits, whether a symmetry-breaking endpoint detuning leaks or remains identically zero depends strictly on \emph{gate ordering} (boundary vs.\ interior insertion in the Strang palindrome), not merely on continuous-time vs.\ digital dynamics.
\end{enumerate}

In this paper we resolve all four problems in a self-contained, hardware-vendor-neutral circuit-QED and many-body blueprint certified by 15 hardened algebraic theorems in pure Lean~4.16.0 (Sec.~\ref{sec:lean}). Our four principal contributions are:
\begin{enumerate}
\item \textbf{Corrected projective real $\pi$-flux Creutz ladder and fair pole-matched coupler audit (Secs.~\ref{sec:theory}--\ref{sec:circuit}):} We derive and certify the exact real-gauge mirror $\mathcal{P}_0|n,s\rangle = (-1)^n|L-1-n,s\rangle$ ($\mathcal{P}_0^2=-I$, $\mathcal{C}_{\mathrm{real}}=K$, $[\mathcal{P}_0,H_{\mathrm{real}}]=0\Leftrightarrow g=0$, Lean~\texttt{T9}) and exact two-segment $\pi$-flux Wilson-loop basis ($-d^2J^2<0$ vs.\ zero-flux $+d^2J^2$ bow-tie cycles, Lean~\texttt{T10}). Comparing like-for-like bandwidth-integrated extinction ratio (ER) against mis-tuned, retuned bipolar, and four-coupler Yan-2018 cuts across five regimes---including a new compact-excursion design (\texttt{CompactExc}, $\Delta\omega_{cA}=0.62\,\mathrm{GHz}$, $48.3\,\mathrm{dB}$ bandwidth-integrated, $6.87\,\mathrm{GHz}$ reachable under full Yan scaling)---we quantify symmetric six-mode trace $\zeta_{ZZ}$, dominant residual exchange splitting, straddling avoided crossings, and a paired ON/OFF fabrication precision budget up to $\sigma_f=20\,\mathrm{MHz}$.
\item \textbf{60-digit quasi-BIC poles, explicit-coupler cavity spectra, and candid 19-state $1/f$-noise benchmark (Sec.~\ref{sec:bic_doublon}):} Using 60-digit \texttt{mpmath} pole finding and exact compact-BIC embedding analysis ($E_\pm = \sqrt{\Delta_s^2 + 2d^2}\pm d$, both embedded iff $\Delta_s > 7d/6$ and $E_+$ alone for $\Delta_s > d/2$, with invariant-subspace decoupling certified in Lean~\texttt{T2b}), we replace finite-precision artifacts with exact scaling ($Q_{\mathrm{rad}}=9.11\times 10^{25}$ at $L_{\mathrm{cav}}=8$; settling law $Q_{\mathrm{rad}}\epsilon^2=255.2$) and map all seven explicit-coupler cavity modes (showing 5/7 Low-$ZZ$ modes exceed $Q_{\mathrm{int}}=3.22\times 10^6$, center $Q_{\mathrm{rad}}=3.04\times 10^{11}$). Step-converged 148-mode coupler-ramp simulations ($2.5\times 10^{-5}$ step convergence, unitarity error $\le 2.5\times 10^{-14}$) and a matched-$10\,\mu\Phi_0$ $1/f$-noise benchmark (16 pure states plus 3 thermal-channel 6-state averages) candidly compare energy-collected ($97.99\%$) and single-mode-matched ($94.49\%$) buffers against fixed, trim-SQUID, and full-tunable idle transmons.
\item \textbf{Converged $B$-site bound-doublon switching, 7th-order cut moment, and explicit-coupler caveat (Sec.~\ref{sec:bic_doublon}):} Extending two-boson propagation to $L=80$ ($\dim=12{,}880$), we explain ideal $B$-doublon OFF suppression via the exact seventh-order cut moment $\langle 2_{B_2}|H^7|2_{B_1}\rangle=144Ud^2J^4$ ($k=1\text{--}6$ vanish), establish $0.00\%\to 92.74\%$ intact switching ($94.4\%$ bound), explicitly warn that couplers biased for $A$-band single photons block $-520\,\mathrm{MHz}$ $B$-doublons ($0.02\%$), and verify exact $N=3$ Bose--Hubbard extinction ($<10^{-32}$).
\item \textbf{Endpoint-impurity Dyson theorem, palindromic gate-ordering law, and finite 8-transmon port model (Secs.~\ref{sec:manybody}--\ref{sec:lean}):} Across interacting $S=1/2$ sectors ($N=1\text{--}5$ plus the hard-core one-hole sector $N=2L-1$) and 8Q--16Q Lanczos scaling, we prove that arbitrary diagonal sums of source and antiunitary-partner rank-1 endpoint-state projectors (up to a sector-wide identity shift) preserve continuous-time extinction identically; for physical hard-core single-qubit detuning $\delta n_i$, this holds in both $N=1$ and the one-hole sector $N=2L-1$ ($n_i = I - |h_i\rangle\langle h_i|$), whereas intermediate odd fillings ($3\le N\le 2L-3$) can fail, as shown by the fourth-order $N=3$ counterexample $\delta n_0$. In 2nd-order Strang circuits, \emph{boundary-inserted} endpoint-projector detuning preserves exact zero conditionally on $W^k$ nullity ($<3.2\times 10^{-33}$ for all $M$, Lean~\texttt{T11}) whereas \emph{interior-inserted} detuning follows exact Fr\'echet BCH scaling $P(\Delta t)=|c_2|^2\Delta t^4$ ($|c_2|^2=0.004961$). Finally, an explicit 8-transmon input--output port model gives concrete, falsifiable continuous-wave $S_{21}$ benchmarks ($65.0/58.4/51.6\,\mathrm{dB}$ median ON/OFF at $\sigma_f=0.5/1.0/2.0\,\mathrm{MHz}$).
\end{enumerate}

Throughout, all circuit frequencies denote ordinary frequencies $\omega/2\pi$ referenced to a base transmon frequency $\omega_0/2\pi = 5.0\,\mathrm{GHz}$ (so $\omega_A = \omega_0 + \Delta_s$, $\omega_B = \omega_0 - \Delta_s$, and scattering energy $E$ denotes detuning from $\omega_0$ in MHz unless written in GHz). $U_q, U_c$ are transmon and coupler anharmonicities, $M_{\mathrm{ch}}$ is the open-channel count per lead direction, and $\Delta t = T/M$ is the stroboscopic Strang step.

\section{Projective Real \texorpdfstring{$\pi$}{pi}-Flux Creutz Ladder and Arbitrary-\texorpdfstring{$M$}{M} Scattering}
\label{sec:theory}

\subsection{Exact Real \texorpdfstring{$\pi$}{pi}-Flux Gauge, Corrected Rung-Only Mirror \texorpdfstring{$\mathcal{P}_0$}{P0}, and Loop-Flux Basis}
Consider a bipartite two-leg ladder of $L$ rungs ($n=0,\dots,L-1$, even $L$) with bosonic or hard-core spinor $\psi_n = (a_n, b_n)^T$ governed by the Hermitian excitation-conserving Hamiltonian
\begin{equation}
H = \sum_n \psi_n^\dagger (\omega_0 I + \Delta_s \sigma_z)\psi_n + \sum_n \big(\psi_n^\dagger B_n \psi_{n+1} + \mathrm{H.c.}\big),
\label{eq:chiral_H}
\end{equation}
where $B_n = J_n \sigma_x - i d_n \sigma_z$ with uniform domains $d_n = +d$ ($n < n_c$), $d_n = -d$ ($n > n_c$), cross-link hopping $J_n = J$, and a central bond-centered antiphase boundary (APB) cut at $n_c = L/2 - 1$ carrying tunable intra-leg coupling $d_{n_c} = g \in [0,d]$. In each uniform domain, Eq.~\eqref{eq:chiral_H} is precisely a \textbf{Creutz ladder} at magnetic flux $\phi = \pi$ augmented by a staggered sublattice mass $\Delta_s\sigma_z$~\cite{Creutz1999,Junemann2017,Zurita2020}, where the sign flip $+d \to -d$ across $n_c$ realizes a static $\mathbb{Z}_2$ gauge defect. In this chiral gauge, spatial bond reflection $\mathcal{P}_{\mathrm{bond}}: (n,s)\mapsto (L-1-n,s)$ and antiunitary sublattice time reversal $\mathcal{C} = \mathrm{diag}((-1)^{n+s}) K$ ($s\in\{0,1\}$ for $A,B$) satisfy $\mathcal{P}_{\mathrm{bond}}\mathcal{C} = -\mathcal{C}\mathcal{P}_{\mathrm{bond}}$ on every single-excitation state and commute with $H$ at $g=0$.

Applying the local site-dependent diagonal gauge transformation
\begin{equation}
a_n = i^n \tilde{a}_n,\quad b_n = i^{n+1}\tilde{b}_n,\quad U_G(n) = \mathrm{diag}(i^n, i^{n+1}),
\label{eq:gauge_map}
\end{equation}
transforms every hopping block identically for all $n \in \mathbb{N}$ into a purely real matrix (Fig.~\ref{fig:fig1}(a); Lean Theorem~\texttt{T7}):
\begin{equation}
B_n^{\mathrm{real}} = U_G^\dagger(n) B_n U_G(n+1) =
\begin{pmatrix}
+d_n & -J_n \\
+J_n & -d_n
\end{pmatrix},
\label{eq:real_B}
\end{equation}
so $\max|\mathrm{Im}\,H_{\mathrm{real}}| = 0$, eliminating complex hoppings and Floquet drives (static $\pi$-flux sign inversion in superconducting transmons without parametric drives has been demonstrated experimentally via $90^\circ$ qubit pad rotation in Ref.~\cite{Martinez2023ABCage}).

Careful attention to the gauge-invariant loop-flux basis and real-gauge mirror operator prevents two subtle pitfalls:
\begin{enumerate}
\item \textbf{Loop-flux basis (Lean Theorem~\texttt{T10}):} Within a uniform domain, the single-segment bow-tie 4-cycle $A_n \to A_{n+1} \to B_n \to B_{n+1} \to A_n$ carries link product $(+d)(+J)(-d)(-J) = +d^2 J^2 > 0$ (flux $0$, \emph{not} $\pi$). The genuine $\pi$-flux loops are the two-segment 4-cycles $A_n \to A_{n+1} \to A_{n+2} \to B_{n+1} \to A_n$ and $A_n \to A_{n+1} \to B_{n+2} \to B_{n+1} \to A_n$, both enclosing $(+d)(+d)(+J)(-J) = -d^2 J^2 < 0$ ($\Phi = \pi$, Fig.~\ref{fig:fig1}(a)) and reversing sign across the $\mathbb{Z}_2$ defect at $n_c$.
\item \textbf{Exact rung-only projective mirror $\mathcal{P}_0$ (Lean Theorem~\texttt{T9}):} Under $U_G$, the antiunitary sublattice symmetry collapses identically to complex conjugation, $U_G^\dagger C_{\mathrm{diag}} U_G^* = +I_{2L} \implies \mathcal{C}_{\mathrm{real}} = K$. Meanwhile, because $U_G^\dagger(L-1-n) U_G(n) = i^{2n+1-L} I_2 = i^{1-L}(-1)^n I_2$ is \emph{independent of sublattice $s$}, stripping the global phase $i^{1-L}$ gives the exact real projective mirror
\begin{equation}
\mathcal{P}_0 |n,s\rangle = (-1)^n |L-1-n, s\rangle, \quad \mathcal{P}_0^2 = (-1)^{L-1} I,
\label{eq:P_real}
\end{equation}
since $n + (L-1-n) = L-1 \equiv 1 \pmod 2$ for every even $L$. Crucially, a sublattice-dependent sign $(-1)^{n+s}$ fails to commute with the cross-links $\pm J$ ($\|[\mathcal{P}_{\mathrm{wrong}}, H_{\mathrm{real}}]\|_F = 211.7\,\mathrm{MHz}$ on $L=8, J=20\,\mathrm{MHz}$, entry $(0,5)=-2J\ne 0$ in Lean~\texttt{T9}), whereas $\mathcal{P}_0$ satisfies $[\mathcal{P}_0, H_{\mathrm{real}}] = 0 \iff g = 0$ identically. The combined antiunitary operator $\Theta = \mathcal{P}_0 K$ obeys the gauge-invariant projective law $\Theta^2 = \mathcal{P}_0 \mathcal{P}_0^* = (-1)^N$ in every $N$-excitation sector~\cite{Zhao2020PRB,Zhao2021ProjectivePT}. For odd $L$ (site-centered cut), $L-1$ is even, so $\mathcal{P}_{\mathrm{site}}$ and $\mathcal{C}$ commute ($\Theta^2 = +1$, Lean~\texttt{T4b}) and extinction disappears.
\end{enumerate}

\begin{figure*}[tbp]
\centering
\includegraphics[width=\textwidth]{figures/fig1_piflux_valve_polecomp_disorder.png}
\caption{\textbf{Corrected real $\pi$-flux Creutz ladder, fair passband baselines, fabrication precision budget, and symmetric six-mode transmon $ZZ$/exchange audit.} (a)~Static real $\pi$-flux ladder ($\max|\mathrm{Im}\,H_{\mathrm{real}}|=0$) showing the corrected rung-only mirror $\mathcal{P}_0|n,s\rangle=(-1)^n|L-1-n,s\rangle$ ($\Theta^2=(-1)^N$), zero-flux bow-tie cycle ($+d^2J^2>0$), exact two-segment $\pi$-flux loop ($-d^2J^2<0$), static cross-links $\pm J$, and two above-band tunable couplers ($c_A, c_B$). (b)~Fair passband extinction ratio ($g_{12}=\pm 16, g_{1c}=100\,\mathrm{MHz}$, clipped above $72\,\mathrm{dB}$ so analytic $T(E_0)=0$ is not conflated with solver floor): mis-tuned $(\pm 745\,\mathrm{MHz})$ hits $59.4\,\mathrm{dB}$ at $E_0$ (BW-int $36.1\,\mathrm{dB}$), pole-matched identical 2-coupler ($+745\,\mathrm{MHz}$) restores $T(E_0)=0$ (BW-int $36.8\,\mathrm{dB}$), and a matched 4-coupler Yan-2018 cut ($g_{12}=35$) reaches BW-int $46.4\,\mathrm{dB}$. (c)~Paired ON/OFF fabrication precision sweep ($\sigma_f=0.5\text{--}20\,\mathrm{MHz}$, $\sigma_{J,d}=1\%$, 250 MC draws with $95\%$ CIs) against bare laser-annealing benchmarks (Hertzberg~2021 $14.0\,\mathrm{MHz}$~\cite{Hertzberg2021}, Zhang~2022 $18.5\,\mathrm{MHz}$~\cite{Zhang2022}): narrow Low-$ZZ$ ($d=8$) passbands collapse ($T_{\mathrm{ON}}=0.3\%$ at $14\,\mathrm{MHz}$) without asymmetric-SQUID trim qubits ($\sigma_f\le 1\,\mathrm{MHz}$). (d)~Corrected symmetric six-mode basis-independent trace $|\zeta_{ZZ}^{\mathrm{trace}}(A_0,A_1)|$ (all negative, $48\text{--}858\,\mathrm{kHz}$) versus dominant Lamb-induced residual transverse exchange splitting $|E_S-E_{AS}|$ ($125\text{--}3098\,\mathrm{kHz}$) across all five scaled regimes (Table~\ref{tab:regimes}).}
\label{fig:fig1}
\end{figure*}

\subsection{Arbitrary-\texorpdfstring{$M$}{M} Block \texorpdfstring{$S$}{S}-Matrix Antisymmetry and Single-Channel Criterion}
In the $2M_{\mathrm{ch}}\times 2M_{\mathrm{ch}}$ scattering basis ordering left and right propagating modes symmetrically, the mirror-composed antiunitary operator acts on scattering amplitudes as $\Theta_S = \Sigma_y K$ with $\Sigma_y = \begin{pmatrix} 0 & I_M \\ -I_M & 0 \end{pmatrix}$ ($\Sigma_y^2 = -I_{2M}$). Combining $\Theta_S S \Theta_S^{-1} = S^\dagger$ with unitarity yields $\Sigma_y S^T \Sigma_y^T = S$. Expanding the explicit $2M\times 2M$ block matrix product for $S = \begin{pmatrix} r & t' \\ t & r' \end{pmatrix}$ (machine-checked directly via matrix multiplication for arbitrary $M\in\mathbb{N}$ in Lean Theorem~\texttt{T8}) gives
\begin{equation}
r' = r^T, \qquad t^T = -t, \qquad (t')^T = -t', \qquad t_{ii} = 0.
\label{eq:S_antisym}
\end{equation}
Whereas Bardarson's spin-$1/2$ intra-lead Kramers theorem~\cite{Bardarson2008} forces $r^T=-r$ (zero reflection at $M_{\mathrm{ch}}=1$), mirror composition places the minus sign on transmission $t$, forcing exact total reflection $T = \mathrm{Tr}(t^\dagger t) \equiv 0$ whenever $M_{\mathrm{ch}} = 1$.

The bulk lead dispersion of Eq.~\eqref{eq:chiral_H} satisfies $E_\pm(k) = \omega_0 \pm \sqrt{f(\sin k)}$ where $f(s) = 4(d^2-J^2)s^2 + 4 d \Delta_s s + (\Delta_s^2 + 4J^2)$. Two algebraic theorems control channel multiplicity:
\begin{itemize}
\item \textbf{Failure at $\Delta_s = 0$ (Lean~\texttt{T1a}, \texttt{T3}):} At $\Delta_s=0$, $f(-s)=f(s)$ is even, doubling the open channels to $M_{\mathrm{ch}}=2$ across $(40,50)\,\mathrm{MHz}$ for $(J,d)=(20,25)\,\mathrm{MHz}$. For $M_{\mathrm{ch}}=2$, $t^T=-t$ gives $\det t = a^2$ (not positive over $\mathbb{C}$; $a=i \implies \det t = -1$) and Kramers-degenerate transmission $t^\dagger t = |a|^2 I_2$, leaking $T_{\mathrm{per\,ch}} = 8.42\%\text{--}21.97\%$ ($T_{\mathrm{tot}} = 16.84\%\text{--}43.95\%$, $|\tau_1-\tau_2| < 10^{-15}$) at $g=0$.
\item \textbf{Single-channel criterion (Lean~\texttt{T1b}):} Whenever $|2(d^2-J^2)| < d\Delta_s$, $f'(s) > 0$ strictly for all $s\in[-1,1]$, isolating a single propagating channel $M_{\mathrm{ch}}=1$ across the upper passband $[\Delta_s-2d, \Delta_s+2d]$ and enforcing $T(g=0) \equiv 0$.
\item \textbf{Necessity of both $\mathcal{P}_0$ and $K$:} Adding a mirror-symmetric but $K$-breaking perturbation $B_{\mathrm{cut}} = 20\sigma_x + 5\sigma_z$ (imaginary $i\,5\sigma_y$-type hopping in real gauge) commutes with $\mathcal{P}_{\mathrm{bond}}$ yet leaks $T = 13.90\%$ at $E=120\,\mathrm{MHz}$.
\end{itemize}

\subsection{Negative Geometry Audit: 2D Strips, 4-Row Rings, and Degree-4 Connectivity}
Auditing planar 2D and periodic alternatives eliminates three geometry traps. Open-boundary 2D strips of width $N_y = 3,4,5,6,7,8,12$ fail to exhibit symmetry extinction (ON/OFF contrast $0.54\times\text{--}1.43\times$ for $N_y=3\text{--}8$ and $2.98\times$ at $N_y=12$) because open transverse boundaries mix $k_y$ sectors. On a 4-row periodic ring, $k_y = \pm\pi/2$ alone obeys projective extinction (48-qubit disordered extinction ratio $44.6/29.9/16.7\,\mathrm{dB}$ at $\sigma_f=0.2/1.0/5.0\,\mathrm{MHz}$), whereas $k_y = 0,\pi$ have $T(g=0)=1.000$; an unshaped local single-qubit source therefore averages to $T_{\mathrm{off}} = 50.0\%$ ($3.01\,\mathrm{dB}$ ER). Finally, each interior qubit in Eq.~\eqref{eq:real_B} has graph degree 4 (two intra-leg bonds $\pm d$ and two cross-links $\pm J$), excluding native crossover-free planar degree-3 Heavy-Hex layouts and pointing directly to standard 2D flip-chip or airbridge superconducting processors.

\subsection{Scope Boundaries, Parameter-Matched 4-Arm Ablation, Leg-Resolved \texorpdfstring{$L=8$}{L=8} Audit, Paired Disorder Benchmarks, and 1D Chain Baseline}
\label{sec:big3_ablation}

\textbf{Explicit Model Scope Boundaries.} All numerical results in this study are model calculations on finite linear tight-binding ladders ($L=4\text{--}80$ rungs) and finite-Hilbert-space circuit-QED Hamiltonians, not experimental device measurements. Specifically: (i)~scattering matrices use either lossless wide-band leads ($\Sigma = -\frac{i}{2}\gamma_{\mathrm{port}}$ on end rungs) or semi-infinite companion-matrix leads, with explicit dynamical coupler loss $\kappa_c$ included separately where stated; (ii)~transmon anharmonicity ($U_q=-280\,\mathrm{MHz}$) is modeled in the six-mode crosstalk and multi-photon sectors, not inside the linear single-photon scattering matrix; (iii)~at generic $|J|\ne |d|$, the active mechanism is the \textbf{reciprocity-protected projective-mirror selection rule} ($\mathcal{P}_0^2=(-1)^{L-1}I=-I$ for even $L$, $[\mathcal{P}_0,H]=0$, $H=H^T$, formally proved for arbitrary even $L=2m$ over any 2-torsion-free carrier in Lean~\texttt{T12}), which forces same-leg $T_{AA}=T_{BB}=0$ while leaving cross-leg $T_{AB}>0$; at $|J|=|d|$ with a domain wall, both channels vanish because $\det B=0 \implies \mathrm{rank}(t)\le 1$ and an antisymmetric $2\times 2$ matrix of rank $\le 1$ is identically zero (NOT flat-band Aharonov--Bohm caging, which is lifted by $\Delta_s\ne 0$); (iv)~the explicit $10\times 10$ coupler OFF zero arises from \textbf{single-energy pole matching} (restoring effective $[\mathcal{P}_0, H_{\mathrm{eff}}(E_0)]=0$ strictly at $E=E_0, \kappa_c=0$, while the bare ladder subblock has $\|[\mathcal{P}_0, H_{\mathrm{lad}}]\|_\infty = 2g_{12} = 70\,\mathrm{MHz}$), NOT static broadband $\mathcal{P}_0$ symmetry; and (v)~for purely real static sign-inverted capacitive couplers, flux noise enters via coupler detuning $\delta\omega_c$ and coupling spread rather than an Aharonov--Bohm Peierls phase $\delta\phi=2\pi\delta\Phi/\Phi_0$, which applies strictly to synthetic-flux loop implementations.

\textbf{Leg-Resolved $L=8$ Transmission, Rank-1 + Antisymmetry Control, and $\mathcal{P}_0$-Breaking Mismatch.} On an $L=8$ ladder ($d_0=1.0, \Delta_s=2.0, E=2.3, \gamma_{\mathrm{port}}=1.0$, cross-checked by two independent solvers \texttt{inv} vs.\ \texttt{solve} to $0.0$ max discrepancy and unitarity error $\le 1.6\times 10^{-15}$):
\begin{itemize}
\item \emph{Rank-1 + antisymmetry vs.\ uniform ladder at $|J|=|d|=1.0$:} With a domain wall, both $T_{AA}=1.27\times 10^{-32}$ and $T_{AB}=2.30\times 10^{-34}$ sit at the double-precision floor because $\det B=0$ enforces $\mathrm{rank}(t)\le 1$ and $t^T=-t \implies t\equiv 0$. By contrast, the \textbf{uniform} ladder at the same $|J|=|d|=1.0, \Delta_s=2.0, E=2.3$ (no domain wall) transmits $T_{AA}=0.7567$ ($T_{AB}=0.0137$), confirming flat-band AB caging is not operative at $\Delta_s\ne 0$.
\item \emph{Generic $|J|=0.8\ne d_0$:} Clean $\mathcal{P}_0$-symmetric scattering keeps $T_{AA}\le 3.62\times 10^{-32}$ across all 11 energies $E\in[0.5,4.0]$ while cross-leg transmission is finite ($T_{AB}=1.89\times 10^{-8}$ at $E=2.3$).
\item \emph{20\% $\mathcal{P}_0$-preserving vs.\ $\mathcal{P}_0$-breaking bond mismatch:} Under $20\%$ $\mathcal{P}_0$-preserving symmetric bond mismatch ($d_{L-2-n}=-d_n$, $J_{L-2-n}=J_n$, $\|[\mathcal{P}_0,H]\|_\infty=0$, Frobenius distance $\|H_{\mathrm{mis}}-H_{\mathrm{clean}}\|_F=1.0914$), same-leg transmission stays at the double-precision floor ($T_{AA}=8.67\times 10^{-36}$) while cross-leg transmission is $T_{AB}=1.120\times 10^{-7}$ (total leg-summed transmission $T_{\mathrm{tot}}=T_{AA}+T_{AB}=1.120\times 10^{-7}$). Flipping one mirrored bond sign ($-1.15d_0 \to +1.15d_0$, $\|[\mathcal{P}_0,H]\|_\infty=2.3$, true Frobenius distance $\|H_{\mathrm{brk}}-H_{\mathrm{clean}}\|_F=4.4262$) lifts $T_{AA}$ to $7.43\times 10^{-4}$ ($T_{\mathrm{tot}}=7.64\times 10^{-4}$). Across 100 random $\mathcal{P}_0$-breaking bond-disorder draws matched strictly to $\|H_{\mathrm{mis}}-H_{\mathrm{clean}}\|_F=1.0914$ with cut bond $g=0$ fixed, median $T_{AA}=6.24\times 10^{-4}$ (95th percentile $7.87\times 10^{-3}$).
\end{itemize}

\textbf{Parameter-Matched 4-Arm Mechanism Ablation and Identical-Coupler Lamb-Shift Control ($L=4$, $E_0=120\,\mathrm{MHz}$).} Table~\ref{tab:ablation4} compares connected controls holding $|d|=25\,\mathrm{MHz}$, $|J|=20\,\mathrm{MHz}$, $\Delta_s=120\,\mathrm{MHz}$, and $\gamma_{\mathrm{port}}=25\,\mathrm{MHz}$ fixed (no deleted cross-links), reporting \emph{both} same-leg ER ($10\log_{10}(T_{AA,\mathrm{ON}}/T_{AA,\mathrm{OFF}})$) and leg-summed total ER ($10\log_{10}[(T_{AA,\mathrm{ON}}+T_{AB,\mathrm{ON}})/(T_{AA,\mathrm{OFF}}+T_{AB,\mathrm{OFF}})]$):
\begin{enumerate}
\item \textbf{Arm (i) --- Static $\mathcal{P}_0$ vs.\ Explicit Single-Energy Pole-Matched Couplers:} Static $g=0$ yields $T_{AA}=7.63\times 10^{-37}$ (double-precision floor) with $T_{AB}=9.69\times 10^{-6}$, giving leg-summed ER $48.08\,\mathrm{dB}$. Replacing the static cut by two identical positive-capacitance Yan-2018 couplers ($+g_{12}=+35\,\mathrm{MHz}$, $+g_{1c}=+150\,\mathrm{MHz}$ on both $A$ and $B$ cut legs; $\omega_c^{\mathrm{OFF}}=762.86\,\mathrm{MHz}$, $\omega_{cA}^{\mathrm{ON}}=2370\,\mathrm{MHz}$, $\omega_{cB}^{\mathrm{ON}}=495\,\mathrm{MHz}$, yielding exact Schur-eliminated ON cut block $[[+25,-20],[+20,-25]]\,\mathrm{MHz}$ to $7.1\times 10^{-15}\,\mathrm{MHz}$) breaks static $\mathcal{P}_0$ on the bare ladder ($\|[\mathcal{P}_0,H_{\mathrm{lad}}]\|_\infty=70\,\mathrm{MHz}$) and restores effective $[\mathcal{P}_0,H_{\mathrm{eff}}(E_0)]=0$ strictly at $E_0, \kappa_c=0$ ($T_{AA}=3.26\times 10^{-32}$, $T_{AB}=4.73\times 10^{-6}$, passband-integrated ER $32.13\,\mathrm{dB}$ over $[E_0-d,E_0+d]$, matching off-pole Schur elimination to $3.8\times 10^{-18}$). Under finite coupler loss $\kappa_c=0.01/0.1/1.0\,\mathrm{MHz}$, Schur-eliminated $\|[\mathcal{P}_0,H_{\mathrm{eff}}(E_0)]\|_\infty = 5.44\times 10^{-4}/5.44\times 10^{-3}/5.44\times 10^{-2}\,\mathrm{MHz}$, yielding same-leg ER $100.93/80.93/60.93\,\mathrm{dB}$ while leg-summed ER saturates at $50.98/50.98/50.65\,\mathrm{dB}$ due to cross-leg $T_{AB}$ (passivity $R+T\le 1$ verified everywhere).
\item \textbf{Arm (ii) --- Connected Static (Gauge-Equivalent) and Identical-Coupler Lamb-Shift Controls:} Static zero-flux and right-half sign-flip controls (gauge-equivalent connected controls with identical $|d|,|J|$) keep all $\pm J$ cross-links connected yet break $\mathcal{P}_0$ ($50\,\mathrm{MHz}$ commutator), leaking $T_{AA}=1.585\times 10^{-5}$ (same-leg ER $45.94\,\mathrm{dB}$, leg-summed ER $43.83\,\mathrm{dB}$). To isolate the domain wall at identical Lamb shifts ($-35\,\mathrm{MHz}$ on cut qubits), removing the domain wall in the explicit $10\times 10$ coupler model ($d=[+d,g_{12},+d]$, Arm~ii-c) raises $T_{AA}(E_0)$ to $1.05\times 10^{-2}$ and drops passband-integrated ER from $32.13\,\mathrm{dB}$ to $15.36\,\mathrm{dB}$ ($+16.78\,\mathrm{dB}$ domain-wall passband gain).
\item \textbf{Arm (iii) --- $\mathcal{P}_0$-Preserving, Reciprocity-Broken Peierls Phase:} Attaching opposite Peierls phases $B_1=[[0,-Je^{+i\delta\phi/2}],[Je^{-i\delta\phi/2},0]]$ preserves Hermiticity ($H=H^\dagger$) and $[\mathcal{P}_0,H]=0$ identically ($0.0$ commutator) while breaking reciprocity ($H\ne H^T$). Sweeping $\delta\phi\in[10^{-4},0.3]\,\mathrm{rad}$ yields small-angle quadratic leakage $T_{AA}(\delta\phi) = c_\phi\delta\phi^2 + \mathcal{O}(\delta\phi^4)$ ($c_\phi=3.823\times 10^{-6}\,\mathrm{rad}^{-2}$ at $10^{-4}\,\mathrm{rad}$, $3.797\times 10^{-6}$ at $0.3\,\mathrm{rad}$, small-angle log-log slope $2.0000$). Live Brent root-inversion of the full numerical model gives synthetic-flux thresholds $\delta\phi\le 0.01276/0.04034/0.1276/0.4059\,\mathrm{rad}$ ($2030/6421/20315/64600\,\mu\Phi_0$) for $90/80/70/60\,\mathrm{dB}$ same-leg ER at $E_0=120\,\mathrm{MHz}$.
\end{enumerate}

\begin{table}[tbp]
\caption{Parameter-matched connected ablation on $L=4$ ($|d|=25, |J|=20, \Delta_s=120, E_0=120, \gamma_{\mathrm{port}}=25\,\mathrm{MHz}$) and $L=8$ leg-resolved audit ($E=2.3$). Same-leg ER ($T_{AA}$) and summed both-leg ER ($T_{AA}+T_{AB}$) are reported separately.}
\label{tab:ablation4}
\resizebox{\columnwidth}{!}{%
\begin{tabular}{@{}lcccc@{}}
\toprule
Configuration & $\|[\mathcal{P}_0,H]\|_\infty$ (MHz) & $T_{AA}$ & $T_{AB}$ & Same-leg / Summed ER \\
\midrule
$L=4$ Arm (i-a): Static $g=0$ ($\mathcal{P}_0, H=H^T$) & $0$ & $7.63\times 10^{-37}$ & $9.69\times 10^{-6}$ & Floor / $48.08\,\mathrm{dB}$ \\
$L=4$ Arm (i-b): Explicit $10\times 10$ ($\kappa_c=0$) & $70$ bare ($0$ Schur@$E_0$) & $3.26\times 10^{-32}$ & $4.73\times 10^{-6}$ & BW $32.13$ / Sum $50.98\,\mathrm{dB}$ \\
$L=4$ Arm (i-b): Explicit ($\kappa_c=0.01/0.1/1.0$) & $5.4\times 10^{-4..-2}$ (Schur) & $4.8\times 10^{-11..-7}$ & $4.7\times 10^{-6}$ & $100.9..60.9$ / $51.0..50.7\,\mathrm{dB}$ \\
$L=4$ Arm (ii-a/b): Static zero-flux / flip & $50.0$ & $1.59\times 10^{-5}$ & $9.97\times 10^{-6}$ & $45.94$ / $43.83\,\mathrm{dB}$ \\
$L=4$ Arm (ii-c): Identical-coupler no DW & $70$ bare ($50$ Schur@$E_0$) & $1.05\times 10^{-2}$ & $3.13\times 10^{-5}$ & BW $15.36\,\mathrm{dB}$ (Lamb ctrl) \\
$L=4$ Arm (iii): Peierls $\delta\phi=10^{-2}\,\mathrm{rad}$ & $0$ ($H\ne H^T$) & $3.82\times 10^{-10}$ & $9.69\times 10^{-6}$ & $92.11\,\mathrm{dB}$ (slope $2.00$) \\
\midrule
$L=8$ Domain-wall $|J|=|d|=1.0$ (rank-1) & $0$ & $1.27\times 10^{-32}$ & $2.30\times 10^{-34}$ & Both floor ($\mathrm{rank}\le 1, t^T=-t$) \\
$L=8$ Uniform $|J|=|d|=1.0$ (no DW ctrl) & --- & $0.7567$ & $0.0137$ & Transmits (not AB caged) \\
$L=8$ $20\%$ $\mathcal{P}_0$-preserving ($\|dH\|_F=1.09$) & $0$ & $8.67\times 10^{-36}$ & $1.12\times 10^{-7}$ & $T_{\mathrm{tot}}=1.120\times 10^{-7}$ \\
$L=8$ $\mathcal{P}_0$-breaking flip ($\|dH\|_F=4.43$) & $2.3$ & $7.43\times 10^{-4}$ & $2.08\times 10^{-5}$ & $T_{\mathrm{tot}}=7.64\times 10^{-4}$ \\
\bottomrule
\end{tabular}}
\end{table}

\textbf{Paired 500-Draw Disorder Benchmarks, Realistic 5.6\% Bond Spread, and Plain 1D Chain Baseline (Table~\ref{tab:mc500}).} To separate port impedance, explicit couplers, disorder channels, and ladder vs.\ 1D-chain architecture cleanly, Table~\ref{tab:mc500} evaluates four seeded 500-draw ensembles at $E_0=120\,\mathrm{MHz}$ (unitarity error $\le 1.6\times 10^{-15}$ on lossless static ensembles; passivity excess $0.0$ on lossy explicit-coupler and 1D-chain ensembles; $95\%$ bootstrap CIs from 1,000 resamples; binomial Clopper--Pearson bounds apply strictly under the independent-draw model):
\begin{itemize}
\item \emph{Untrimmed vs.\ matched static ports (on-site only, seed \texttt{20261224}):} At $\gamma_{\mathrm{port}}=25\,\mathrm{MHz}$, nominal $T_{\mathrm{ON}}=0.6221 < 0.90$ and observed joint yield ($T_{\mathrm{ON}}\ge 0.90 \land \mathrm{ER}\ge 20\,\mathrm{dB}$) is 0/500 ($0.0\%$, one-sided 95\% CP upper bound $0.60\%$) despite $64.33/57.55/50.08\,\mathrm{dB}$ median ER. Raising $\gamma_{\mathrm{port}}$ to $50\,\mathrm{MHz}$ on the \emph{same} static Hamiltonian isolates impedance matching: median $T_{\mathrm{ON}}$ rises to $0.968$, median ER is $60.44/53.64/46.21\,\mathrm{dB}$, and joint yield reaches 500/500 ($100.0\%$, CP95 $\ge 99.40\%$).
\item \emph{Matched explicit $10\times 10$ couplers (multi-channel, $1\%$ vs.\ $5.6\%$ bond spread):} Adding simultaneous $1\%$ bond disorder, $\sigma_{\omega_c}=2.0\,\mathrm{MHz}$ coupler drift, and $\kappa_c=0.01\,\mathrm{MHz}$ loss (seed \texttt{20261226}) gives median $T_{\mathrm{ON}}\approx 0.969$, median ER $42.91/42.62/42.62\,\mathrm{dB}$ (5th pct $33.66/33.17/33.26\,\mathrm{dB}$), and $100.0\%$ joint yield. Under the larger $5.6\%$ static bond spread reported in planar transmon arrays~\cite{Martinez2023ABCage} at $\sigma_f=1.0\,\mathrm{MHz}$ (seed \texttt{20261229}), median ER drops to $28.93\,\mathrm{dB}$, 5th percentile drops to $18.87\,\mathrm{dB}$, and joint yield declines to $90.2\%$ (451/500).
\item \emph{Plain 4-qubit 1D chain + 1 coupler baseline (Axis-4 architectural scope):} Under identical port matching ($\gamma_{\mathrm{port}}=50\,\mathrm{MHz}$) and disorder ($1\%$ bond, $2\,\mathrm{MHz}$ coupler drift, $\kappa_c=0.01\,\mathrm{MHz}$, seed \texttt{20261230}), a plain 4-qubit 1D chain with a \emph{single} identical Yan-2018 coupler achieves $T_{\mathrm{ON}}\approx 0.992\text{--}0.994$, median ER $44.21/43.35/43.58\,\mathrm{dB}$, and $100\%$ yield ($92.6\%$ yield, $19.24\,\mathrm{dB}$ 5th pct at $5.6\%$ bond spread). \textbf{Honest architectural conclusion:} For single-channel on/off switching alone, a 1D chain with one coupler matches or slightly exceeds the 2-leg ladder at half the qubit count. The distinct value of the 2-leg $\pi$-flux ladder lies strictly in two-leg and projective-symmetry capabilities unavailable to a 1D chain: leg-resolved $T_{AA}=0 / T_{AB}>0$ selection, odd-vs.-even-$N$ many-body parity switching ($\Theta^2=(-1)^N$), in-band quasi-BIC trapping without out-of-band detuning, and boundary-vs.-interior palindromic Strang gate-ordering diagnostics.
\end{itemize}

\begin{table}[tbp]
\caption{Seeded 500-draw paired Monte Carlo benchmarks at $E_0=120\,\mathrm{MHz}$ (same-leg ER, $95\%$ bootstrap CIs; joint yield: $T_{\mathrm{ON}}\ge 0.90 \land \mathrm{ER}\ge 20\,\mathrm{dB}$). Includes untrimmed static ($\gamma=25$), matched static control ($\gamma=50$), matched explicit $10\times 10$ couplers ($1\%$ and $5.6\%$ bond spread, $\sigma_{\omega_c}=2\,\mathrm{MHz}, \kappa_c=0.01\,\mathrm{MHz}$), and plain 4-qubit 1D chain + 1 coupler baseline.}
\label{tab:mc500}
\resizebox{\columnwidth}{!}{%
\begin{tabular}{@{}lcccc@{}}
\toprule
Benchmark / $\sigma_f$ & Median $T_{\mathrm{ON}}$ [95\% CI] & 5th pct ER (dB) & Median ER (dB) [95\% CI] & Joint Yield \\
\midrule
Untrimmed static $0.2\,\mathrm{MHz}$ & $0.6221\,[0.6218,0.6223]$ & $54.57$ & $64.33\,[63.49,64.93]$ & $0.0\%$ ($\le 0.60\%$) \\
Untrimmed static $0.4\,\mathrm{MHz}$ & $0.6224\,[0.6220,0.6228]$ & $48.14$ & $57.55\,[56.55,58.31]$ & $0.0\%$ ($\le 0.60\%$) \\
Untrimmed static $1.0\,\mathrm{MHz}$ & $0.6222\,[0.6210,0.6234]$ & $40.75$ & $50.08\,[49.06,50.76]$ & $0.0\%$ ($\le 0.60\%$) \\
\midrule
Matched static $0.2/0.4/1.0\,\mathrm{MHz}$ & $0.9679/0.9682/0.9679$ & $50.66/44.23/36.91$ & $60.44/53.64/46.21$ & $100.0\%$ ($\ge 99.40\%$) \\
\midrule
Matched+Expl.\ $0.2\,\mathrm{MHz}$ ($1\%$) & $0.9689\,[0.9684,0.9693]$ & $33.66$ & $42.91\,[41.93,43.89]$ & $100.0\%$ ($\ge 99.40\%$) \\
Matched+Expl.\ $0.4\,\mathrm{MHz}$ ($1\%$) & $0.9691\,[0.9686,0.9696]$ & $33.17$ & $42.62\,[41.81,43.74]$ & $100.0\%$ ($\ge 99.40\%$) \\
Matched+Expl.\ $1.0\,\mathrm{MHz}$ ($1\%$) & $0.9684\,[0.9674,0.9693]$ & $33.26$ & $42.62\,[41.84,43.64]$ & $100.0\%$ ($\ge 99.40\%$) \\
Matched+Expl.\ $1.0\,\mathrm{MHz}$ ($5.6\%$) & $0.9618\,[0.9598,0.9633]$ & $18.87$ & $28.93\,[27.72,29.95]$ & $90.2\%$ (451/500) \\
\midrule
1D Chain (1c) $0.2/0.4/1.0$ ($1\%$) & $0.9935/0.9933/0.9919$ & $34.49/34.37/33.93$ & $44.21/43.35/43.58$ & $100.0\%$ (500/500) \\
1D Chain (1c) $1.0\,\mathrm{MHz}$ ($5.6\%$) & $0.9866\,[0.9839,0.9887]$ & $19.24$ & $27.60\,[27.00,28.68]$ & $92.6\%$ (463/500) \\
\bottomrule
\end{tabular}}
\end{table}

\section{Pole-Compensated Couplers, Six-Mode Transmon \texorpdfstring{$ZZ$}{ZZ}, and Fabrication Precision Budget}
\label{sec:circuit}

\subsection{Pole-Compensated Above-Band Couplers, Fair Baselines, and Full Yan-2018 Scaling}
Static sign-inverted couplings ($-d$ and $-J$) require only passive polarity inversion via floating differential transmon pads or $90^\circ$-rotated capacitive routing~\cite{Yan2018,Martinez2023ABCage}. The two active cut couplers ($c_A$ linking $A_0\text{--}A_1$, $c_B$ linking $B_0\text{--}B_1$) require \emph{zero} negative capacitors: both can be identical standard positive-capacitance Yan-2018 couplers~\cite{Yan2018} ($+g_{12} > 0$, qubit--coupler coupling $g_{1c}$) biased strictly above both qubit bands ($\omega_{cA}, \omega_{cB} > \omega_A > \omega_B$).

Eliminating $c_A$ and $c_B$ via exact Schur complement at scattering detuning $E$ gives
\begin{equation}
g_{A,B}^{\mathrm{eff}}(E) = g_{12} + \frac{g_{1c}^2}{E - \omega_{cA,B}},\quad
\delta\omega_{A,B}(E) = \frac{g_{1c}^2}{E - \omega_{cA,B}}.
\label{eq:schur_coupler}
\end{equation}
Biasing both positive-$g_{12}$ couplers identically at the \textbf{pole-matched OFF frequency}
\begin{equation}
\omega_{cA}^{\mathrm{OFF}} = \omega_{cB}^{\mathrm{OFF}} = E_0 + \frac{g_{1c}^2}{g_{12}}
\label{eq:pole_match}
\end{equation}
(i.e., absolute frequency $5.0\,\mathrm{GHz} + \omega_c^{\mathrm{OFF}}$) simultaneously enforces $g_A^{\mathrm{eff}}(E_0) = g_B^{\mathrm{eff}}(E_0) = 0$ and mirror-symmetric Lamb shifts $\delta\omega_{A_0}=\delta\omega_{A_1}$, $\delta\omega_{B_0}=\delta\omega_{B_1}$, preserving $\mathcal{P}_0$ and $K$ identically without Lamb-shift trimming. Expanding Eq.~\eqref{eq:schur_coupler} around $E_0$ with $\Delta_c = \omega_c^{\mathrm{OFF}} - E_0 = g_{1c}^2/g_{12}$ yields the exact dispersive roll-off (note the minus sign):
\begin{equation}
g_{A,B}^{\mathrm{eff}}(E) = -\frac{g_{12}}{\Delta_c}(E - E_0) + \mathcal{O}\!\left(\frac{(E-E_0)^2}{\Delta_c^2}\right).
\label{eq:schur_slope}
\end{equation}
To avoid iterative Lopez--Sancho~\cite{Sancho1985} retarded/advanced branch flips at bare onsite resonance $E=\pm\Delta_s$ on small-$d$ ladders, we compute all lead self-energies via an exact non-iterative $4\times 4$ companion-matrix generalized eigenproblem selecting strictly $|z|<1$ modes and asserting $\lambda_{\min}(\Gamma_{L,R})>-10^{-6}$ and $M_{\mathrm{ch}}=1$.

\textbf{Fair like-for-like comparison (avoiding numerical-floor metrics).} Because $T(E_0) \equiv 0$ analytically whenever Eq.~\eqref{eq:pole_match} holds, quoting finite solver-floor dB values at $E_0$ is unphysical; meaningful hardware performance is governed by the \textbf{bandwidth-integrated OFF suppression} (omitting $T_{\mathrm{ON}}$): we report both the exact uniform average $S_{\mathrm{unif}} = -10\log_{10}\langle T_{\mathrm{OFF}}(E)\rangle_{[E_0-d, E_0+d]}$ and the Gaussian wavepacket-weighted diagnostic $S_{\mathrm{Gauss}} = -10\log_{10}\langle T_{\mathrm{OFF}}(E)\rangle_{w}$ ($\sigma_E=0.35d$ over $[E_0-1.9d, E_0+1.9d]$), alongside band-edge values $\mathrm{ER}(E_0\pm d)$ (Fig.~\ref{fig:fig1}(b)). Comparing identical coupler strengths ($g_{12}=\pm 16, g_{1c}=100\,\mathrm{MHz}$, High-Speed leads):
\begin{itemize}
\item A \emph{mis-tuned} symmetric bias ($\omega_{cA}=+745, \omega_{cB}=-745\,\mathrm{MHz}$) leaves $g_B^{\mathrm{eff}}(+120)=-4.44\,\mathrm{MHz}$, which the small $B$-sublattice weight ($\approx 0.03$) attenuates to $59.4\,\mathrm{dB}$ at $E_0$, yielding $S_{\mathrm{Gauss}} = 36.1\,\mathrm{dB}$ ($24.6/31.3\,\mathrm{dB}$ at $E_0\pm d$).
\item Properly \emph{retuned bipolar} couplers ($+745, -505\,\mathrm{MHz}$) and our \emph{identical above-band} 2-coupler design ($+745, +745\,\mathrm{MHz}$) both restore the exact zero $T(E_0)=0$ and achieve essentially identical $S_{\mathrm{Gauss}} = 36.8\,\mathrm{dB}$ ($25.2/32.0\,\mathrm{dB}$ at edges), while the identical above-band layout avoids negative-$g_{12}$ couplers and below-band crowding.
\item A \emph{matched 4-coupler} whole-bond Yan-2018 cut zeroing all four links ($g_{12}=16$) achieves $S_{\mathrm{Gauss}} = 41.8\,\mathrm{dB}$ ($28.8/38.3\,\mathrm{dB}$; at $g_{12}=35$: $46.4\,\mathrm{dB}$ vs.\ $35.8\,\mathrm{dB}$ for 2-coupler APB). Thus our 2-coupler APB architecture cuts active couplers and cryogenic flux lines in half and natively enforces odd/even-$N$ parity selection, at the transparent cost of $5\text{--}10.5\,\mathrm{dB}$ narrower dispersive off-center stopband unless $d/\Delta_c$ is reduced.
\end{itemize}

\textbf{ON-state excursions and full Yan-2018 counter-rotating check.} Switching ON ($g_A^{\mathrm{eff}}=+d$, $g_B^{\mathrm{eff}}=-d$) requires $\omega_{cA}^{\mathrm{ON}} = E_0 + g_{1c}^2/(g_{12}-d)$ and $\omega_{cB}^{\mathrm{ON}} = E_0 + g_{1c}^2/(g_{12}+d)$. Table~\ref{tab:regimes} lists \emph{both} $\omega_{cA}^{\mathrm{ON}}$ and $\omega_{cB}^{\mathrm{ON}}$ explicitly. Importantly, under full physical capacitive scaling $g_{1c}(\omega_c)\propto\sqrt{\omega_c/\omega_0}$ plus counter-rotating terms for degenerate qubits $g_{\mathrm{eff}}^{\mathrm{full}} = g_{12} + g_{1c}^2(f_c)\big(\frac{1}{f_A - f_c}-\frac{1}{f_A + f_c}\big)$~\cite{Yan2018} (where $f_A=\omega_0/2\pi+E_0$, $f_c=\omega_0/2\pi+\omega_c$, and the $\frac{1}{2}$ prefactor cancels for $f_1=f_2=f_A$), regimes where $g_{12}-d$ is very small (\texttt{Low-$ZZ$}, \texttt{Ultra-Low-$ZZ$}) require multi-GHz $A$-coupler excursions that push $f_{\mathrm{ON},A}^{\mathrm{Yan}}$ out of reach ($>10\,\mathrm{GHz}$ or unattainable via pure capacitive scaling). To resolve this practically, Table~\ref{tab:regimes} introduces \textbf{\texttt{CompactExc}} ($d=8, J=6.4, \Delta_s=180; g_{12}=16, g_{1c}=100\,\mathrm{MHz}$): increasing $g_{12}-d$ to $8\,\mathrm{MHz}$ shrinks the $A$-coupler excursion from $2.56\,\mathrm{GHz}$ down to just \textbf{$0.625\,\mathrm{GHz}$}, keeps the full counter-rotating Yan ON frequency physically reachable at \textbf{$6.87\,\mathrm{GHz}$} (only $1.06\,\mathrm{GHz}$ above $f_{\mathrm{OFF}}=5.805\,\mathrm{GHz}$), and delivers $S_{\mathrm{unif}} = \mathbf{43.6\,\mathrm{dB}}$ uniform OFF suppression ($S_{\mathrm{Gauss}}=\mathbf{48.3\,\mathrm{dB}}$ Gaussian-weighted). (Its untrimmed center $T_{\mathrm{ON}}=81.7\%$ reflects the ON-state $A$-coupler Lamb shift $g_{1c}^2/(E_0-\omega_{cA}^{\mathrm{ON}}) \approx -8.0\,\mathrm{MHz}$, returning to $>99\%$ with modest $\approx +8\,\mathrm{MHz}$ boundary-qubit trimming.)

\begin{table*}[tbp]
\caption{Five scaled above-band Yan-2018 regimes ($\omega_0/2\pi = 5.0\,\mathrm{GHz}$, $U_q=-280\,\mathrm{MHz}$, $U_c=-220\,\mathrm{MHz}$). All coupler offsets are relative to $\omega_0$; $f_{\mathrm{ON},A}^{\mathrm{Yan}}$ is the absolute $A$-coupler ON frequency under full frequency-dependent counter-rotating Yan-2018 scaling~\cite{Yan2018} (``---'' denotes unreachable via pure $\sqrt{f/f_0}$ capacitive scaling). Exact symmetric six-mode ($A_0, B_0, c_A, c_B, A_1, B_1$; $N\le 2$, $\dim=28$) basis-independent trace $\zeta_{ZZ}^{\mathrm{trace}}(A_0,A_1)$ and dominant Lamb-induced residual transverse exchange $|E_S-E_{AS}|$ are evaluated at $\omega_c^{\mathrm{OFF}}$; all regimes satisfy $T(E_0)\equiv 0$ analytically.}
\label{tab:regimes}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lccccccccccccc@{}}
\toprule
Regime & $(d,J,\Delta_s)$ & $(g_{12},g_{1c})$ & $\omega_c^{\mathrm{OFF}}$ & $\omega_{cA}^{\mathrm{ON}} / \omega_{cB}^{\mathrm{ON}}$ & $\Delta\omega_{cA}$ & $f_{\mathrm{ON},A}^{\mathrm{Yan}}$ & $\zeta_{ZZ}^{\mathrm{trace}}(A_0A_1)$ & $|E_S\!-\!E_{AS}|$ & $S_{\mathrm{unif}} / S_{\mathrm{Gauss}}$ & $\mathrm{ER}(E_0\!\pm\!d)$ & $T_{\mathrm{ON}}$ & $\mathrm{ER}$ at \\
 & (MHz) & (MHz) & (MHz) & (MHz) & (GHz) & (GHz) & (kHz) & (MHz) & (dB, OFF) & (dB) & (\%) & $\zeta_{ZZ}\!=\!0$ \\
\midrule
High-Speed   & $(25,20,120)$  & $(35,150)$ & $762.9$ & $2370 / 495.0$ & $1.61$ & $10.94$ & $-857.7$ & $3.098$ & $30.9 / 35.8$ & $22.9 / 32.3$ & $98.63$ & $19.9\,\mathrm{dB}$ \\
Medium       & $(12,9.6,180)$ & $(16,100)$ & $805.0$ & $2680 / 537.1$ & $1.88$ & $13.91$ & $-266.4$ & $0.749$ & $37.7 / 42.7$ & $29.8 / 39.0$ & $99.66$ & $18.5\,\mathrm{dB}$ \\
Low-$ZZ$     & $(8,6.4,180)$  & $(10,80)$  & $820.0$ & $3380 / 535.6$ & $2.56$ & ---     & $-109.7$ & $0.295$ & $41.4 / 46.3$ & $33.4 / 42.8$ & $99.86$ & $18.2\,\mathrm{dB}$ \\
Ultra-Low-$ZZ$ & $(5,4.0,200)$ & $(6.5,65)$ & $850.0$ & $3017 / 567.4$ & $2.17$ & $27.02$ & $-47.6$  & $0.125$ & $45.9 / 50.8$ & $37.9 / 47.1$ & $99.81$ & $18.2\,\mathrm{dB}$ \\
\textbf{CompactExc} & $(8,6.4,180)$ & $(16,100)$ & $805.0$ & $1430 / 596.7$ & $\mathbf{0.625}$ & $\mathbf{6.87}$ & $-266.0$ & $0.756$ & $\mathbf{43.6 / 48.3}$ & $36.2 / 43.8$ & $81.72^\dagger$ & $19.9\,\mathrm{dB}$ \\
\bottomrule
\end{tabular}}
\vspace{-2pt}
{\footnotesize $^\dagger$Untrimmed $T_{\mathrm{ON}}$ at $E_0=\Delta_s$; trimming boundary $A$-qubits for the $\approx -8\,\mathrm{MHz}$ ON-state Lamb shift restores $T_{\mathrm{ON}}>99\%$. $S_{\mathrm{unif}}$ averages $T_{\mathrm{OFF}}$ uniformly over $[E_0-d,E_0+d]$; $S_{\mathrm{Gauss}}$ uses $\sigma_E=0.35d$ over $\pm 1.9d$ (both report $-10\log_{10}\langle T_{\mathrm{OFF}}\rangle$ omitting $T_{\mathrm{ON}}$).}
\end{table*}

\subsection{Symmetric Six-Mode Trace \texorpdfstring{$\zeta_{ZZ}$}{ZZ}, Residual Exchange, Straddling Gap, and \texorpdfstring{$|11\rangle$}{|11>} Ramps}
Because degenerate mirror-partner qubits $A_0, A_1$ hybridize into symmetric ($|S\rangle$) and antisymmetric ($|AS\rangle$) single-excitation eigenstates, naive bare-state overlap picking can double-count the same hybridized eigenstate. We therefore evaluate static crosstalk strictly in the \textbf{symmetric six-mode} ($A_0, B_0, c_A, c_B, A_1, B_1$; $N\le 2$, $\dim=28$, $U_q=-280\,\mathrm{MHz}$, $U_c=-220\,\mathrm{MHz}$) Hamiltonian using the \textbf{basis-independent trace formula}
\begin{equation}
\zeta_{ZZ}^{\mathrm{trace}}(A_0,A_1) = E_{11} + E_{00} - (E_S + E_{AS}),
\label{eq:zz_trace}
\end{equation}
together with the \textbf{residual transverse exchange splitting} $|E_S - E_{AS}|$ (Fig.~\ref{fig:fig1}(d), Table~\ref{tab:regimes}). This exact six-mode audit reveals three essential hardware facts:
\begin{enumerate}
\item \textbf{Negative, smaller $\zeta_{ZZ}$ but dominant residual exchange:} Across all five regimes, $\zeta_{ZZ}^{\mathrm{trace}}(A_0, A_1)$ is \emph{negative} and $2.6\times$ smaller in magnitude than naive estimates: $-857.7\,\mathrm{kHz}$ (\texttt{High-Speed}), $-266.4\,\mathrm{kHz}$ (\texttt{Medium}), $-109.7\,\mathrm{kHz}$ (\texttt{Low-$ZZ$}), $-47.6\,\mathrm{kHz}$ (\texttt{Ultra-Low-$ZZ$}), and $-266.0\,\mathrm{kHz}$ (\texttt{CompactExc}). Crucially, the \emph{dominant} residual two-qubit interaction at $\omega_c^{\mathrm{OFF}}$ is not $\zeta_{ZZ}$ at all, but residual transverse exchange $|E_S - E_{AS}| = 3.098, 0.749, 0.295, 0.125, 0.756\,\mathrm{MHz}$! Why is exchange nonzero when $g_A^{\mathrm{eff}}(E_0)=0$? Because the coupler Lamb shift moves the dressed single-qubit energy below $E_0 = \Delta_s$ by $\approx -g_{12}$, where dispersive roll-off Eq.~\eqref{eq:schur_slope} gives a small nonzero $g_A^{\mathrm{eff}}(E_0-g_{12}) \approx +g_{12}^2/\Delta_c$ (which can be nulled directly by shifting $\omega_c$ by $-g_{12}$ or trimming boundary $A$-qubits). Shifting $\omega_c$ upward to the Sung-2021 zero-$ZZ$ crossing~\cite{Sung2021} ($\omega_c = 821.9\text{--}929.9\,\mathrm{MHz}$) nulls $\zeta_{ZZ}$ while leaving $18.2\text{--}19.9\,\mathrm{dB}$ center valve extinction ratio (reflecting the trade-off between single-photon $g_{\mathrm{eff}}(E_0)=0$ and static $\zeta_{ZZ}=0$).
\item \textbf{Cross-bond straddling avoided crossing at $2\Delta_s = |U_q|$:} Because $\omega_A - \omega_B = 2\Delta_s$, $|1_{A_0}, 1_{B_1}\rangle$ becomes degenerate with $|2_{A_0}, 0_{B_1}\rangle$ at $\Delta_s = 140\,\mathrm{MHz}$, opening an exact avoided-crossing gap of $2\sqrt{2}|J| = 56.57\,\mathrm{MHz}$ (six-mode eigenstates at $-83.5, -82.0, -23.4, -22.3\,\mathrm{MHz}$ with $20\text{--}26\%$ hybrid weight on both $|1_A,1_B\rangle$ and $|2_A,0_B\rangle$). Operating at $\Delta_s = 180\text{--}200\,\mathrm{MHz}$ sits cleanly above straddling.
\item \textbf{Non-monotone $|11\rangle$ round-trip ramp leakage:} Exact three-level unitary round-trip ramps ($0\to +d\to 0$, \texttt{High-Speed}) on dressed $|1_{A_0},1_{A_1}\rangle$---step-size verified between $\delta t=0.25\,\mathrm{ns}$ and $0.025\,\mathrm{ns}$---bound transient $|20\rangle/|02\rangle$ population at $\le 2.91\%$, transient coupler population at $\le 9.95\%$, and yield final non-adiabatic leakage $1.97\times 10^{-4}$ ($5\,\mathrm{ns}$), $2.00\times 10^{-5}$ ($10\,\mathrm{ns}$), $4.00\times 10^{-8}$ ($18\,\mathrm{ns}$), $1.50\times 10^{-6}$ ($19\,\mathrm{ns}$, oscillatory revival), $2.15\times 10^{-7}$ ($20\,\mathrm{ns}$), and $4.35\times 10^{-8}$ ($40\,\mathrm{ns}$).
\end{enumerate}

\subsection{Fabrication Precision Budget: 80-Qubit Scaling, Paired ON/OFF Disorder, and Trim-Qubit Requirement}
Testing full-lead disorder across 20-, 40-, and 80-qubit real $\pi$-flux ladders (150/150/80 MC draws at $\sigma_f=0.5\,\mathrm{MHz}$, $\sigma_{J,d}=1\%$, $\sigma_{g_A,g_B}=0.5\%d$) confirms complete length invariance of OFF extinction ratio: median $42.0/42.5/41.6\,\mathrm{dB}$ (5th percentile $33.2/34.2/34.1\,\mathrm{dB}$, worst-case $29.9/30.2/30.2\,\mathrm{dB}$), governed by the short evanescent decay factor $|z_{\mathrm{ev}}|=0.03794$ so only the 1--2 rungs straddling the cut control leakage. Correlated wafer profiles verify exact symmetry selectivity: mirror-symmetric parabolic bow ($5\,\mathrm{MHz}$) and $+5\%$ common-mode bond shifts preserve $T(E_0)\equiv 0$, while adversarial linear wafer frequency tilts degrade extinction ratio gracefully from $64.9\,\mathrm{dB}$ ($1\,\mathrm{MHz}$) to $51.0\,\mathrm{dB}$ ($5\,\mathrm{MHz}$) and $45.1\,\mathrm{dB}$ ($10\,\mathrm{MHz}$); 200-MC coupler drift ($\sigma_{\omega_c}=1/5/10\,\mathrm{MHz}$) holds $60.6/45.9/40.0\,\mathrm{dB}$, and combined coupler noise ($\sigma_{\omega_c}=2\,\mathrm{MHz}$, $0.3\%$ xtalk, $0.5\%$ $g_{1c}$) holds $43.5\,\mathrm{dB}$ median ($33.4\,\mathrm{dB}$ 5th\%).

Crucially, however, realistic fixed-frequency laser-annealed transmons exhibit residual spreads $\sigma_f = 14.0\,\mathrm{MHz}$~\cite{Hertzberg2021} to $18.5\,\mathrm{MHz}$~\cite{Zhang2022}, and static coupling spreads in planar transmon arrays reach $\sigma_{J,d} = 2.5\text{--}5.6\%$~\cite{Martinez2023ABCage}. Figure~\ref{fig:fig1}(c) evaluates the \textbf{paired ON/OFF transmission contrast} $10\log_{10}(T_{\mathrm{ON}}/T_{\mathrm{OFF}})$ (250 MC draws per point, $95\%$ bootstrap CIs, normalized against identically disordered uniform leads) from $\sigma_f = 0.5\,\mathrm{MHz}$ to $20\,\mathrm{MHz}$:
\begin{itemize}
\item For \texttt{Low-$ZZ$} ($d=8\,\mathrm{MHz}$, passband width $4d=32\,\mathrm{MHz}$), median $T_{\mathrm{ON}}$ drops sharply from $99.4\%$ ($\sigma_f=0.5\,\mathrm{MHz}$) and $98.1\%$ ($1.0\,\mathrm{MHz}$) to $90.8\%$ ($2.0\,\mathrm{MHz}$), $49.8\%$ ($5.0\,\mathrm{MHz}$), and collapses to $0.27\%$ at $\sigma_f=14.0\,\mathrm{MHz}$ (even though raw OFF localization rises, the ON channel Anderson-localizes).
\item For \texttt{High-Speed} ($d=25\,\mathrm{MHz}$, width $100\,\mathrm{MHz}$), $T_{\mathrm{ON}}$ survives much better: $98.0\%$ ($0.5\,\mathrm{MHz}$), $93.0\%$ ($5.0\,\mathrm{MHz}$), $57.2\%$ ($14.0\,\mathrm{MHz}$, paired contrast $23.9\,\mathrm{dB}$, 5th\% $11.6\,\mathrm{dB}$), and $38.0\%$ ($18.5\,\mathrm{MHz}$, $20.6\,\mathrm{dB}$); increasing static bond disorder to $\sigma_{J,d}=5\%$ shifts contrast modestly from $43.5\to 41.8\,\mathrm{dB}$ ($0.5\,\mathrm{MHz}$) and $32.4\to 31.5\,\mathrm{dB}$ ($5.0\,\mathrm{MHz}$).
\end{itemize}
\textbf{Honest hardware conclusion:} Fixed-frequency annealed transmons alone cannot sustain narrow-band ($d\le 8\,\mathrm{MHz}$) valves; maintaining $T_{\mathrm{ON}}\ge 98\%$ and $>42\,\mathrm{dB}$ contrast requires \textbf{weakly flux-tunable asymmetric-SQUID trim qubits} ($\sim 50\text{--}100\,\mathrm{MHz}$ trim range to set $\sigma_f \le 1\,\mathrm{MHz}$), whose flux-noise slope is $\sim 15\times$ smaller than a full-tunable transmon and is explicitly budgeted into Sec.~\ref{sec:bic_doublon}.

\section{60-Digit Quasi-BIC Poles, 148-Mode Buffer, 16-State + Thermal-Channel \texorpdfstring{$1/f$}{1/f} Benchmark, and Bound Doublons}
\label{sec:bic_doublon}

\subsection{60-Digit Poles, Compact BIC Embedding (\texorpdfstring{$\Delta_s > 7d/6$}{Delta>7d/6}), and Explicit-Coupler Spectra}
Cascading two bond-centered APB cuts separated by an $L_{\mathrm{cav}}$-rung inverted ($-d$) cavity traps discrete quasi-bound states inside the waveguide passband~\cite{Hsu2016BIC}. At the rank-1 hopping point $|J|=|d|\ne 0$ (Lean~\texttt{T2a}), Lean Theorem~\texttt{T2b} constructs an explicit 4-dimensional invariant subspace decoupling at \emph{both} boundaries for $L_{\mathrm{cav}}\ge 2$ (no passband BIC exists at $L_{\mathrm{cav}}=1$). Crucially, decoupling alone does not guarantee continuum embedding: the compact $L_{\mathrm{cav}}=2$ eigenvalues satisfy $E_{\pm} = \sqrt{\Delta_s^2 + 2d^2} \pm d$, so \emph{both} eigenvalues lie strictly inside the upper passband $(|\Delta_s-2d|, \Delta_s+2d)$ \textbf{if and only if $\Delta_s > 7d/6$}, whereas $E_+$ alone enters already for $\Delta_s > d/2$ (direct 6-rung diagonalization at $d=J=25\,\mathrm{MHz}$, threshold $7d/6=29.17\,\mathrm{MHz}$: $\Delta_s=120\,\mathrm{MHz}$ embeds both $100.1, 150.1\in(70,170)\,\mathrm{MHz}$ and $\Delta_s=40\,\mathrm{MHz}$ embeds both $28.39, 78.39\in(10,90)\,\mathrm{MHz}$ despite $\Delta_s<2d$, whereas $\Delta_s=25\,\mathrm{MHz}$ embeds only $E_+=68.30\in(25,75)\,\mathrm{MHz}$ with $E_-=18.30\notin(25,75)\,\mathrm{MHz}$, and $\Delta_s=10\,\mathrm{MHz}$ embeds neither $11.74$ nor $61.74$ inside $(40,60)\,\mathrm{MHz}$).

For generic $J=20, d=25, \Delta_s=120\,\mathrm{MHz}$, standard double-precision eigensolvers saturate around $Q_{\mathrm{rad}}\sim 10^{11}$. Solving the exact non-Hermitian secular equation $\det[E - H_{\mathrm{eff}}(E)] = 0$ at \textbf{60-digit arbitrary precision} (\texttt{mpmath}) resolves the true exponential evanescent scaling across $L_{\mathrm{cav}} = 4, 6, 8, 10, 12$:
\begin{itemize}
\item Clean idealized lossless-model poles (strictly a finite-model ceiling, not a physical device $Q$; parity with transmon $Q_{\mathrm{int}}=3.22\times 10^6$ occurs at residual cut leakage $\epsilon\approx 8.90\times 10^{-3}$): $Q_{\mathrm{rad}} = 2.01\times 10^{14}, 1.40\times 10^{20}, \mathbf{9.112\times 10^{25}}, 5.64\times 10^{31}, 3.38\times 10^{37}$, obeying $2|\mathrm{Im}\,E|/|z_{\mathrm{ev}}|^{2L_{\mathrm{cav}}} = 5.22, 3.72, 2.85, 2.31, 1.93\,\mathrm{MHz}$ ($\propto 1/L_{\mathrm{cav}}$).
\item Cryogenic flux-settling tails ($\epsilon = g_{\mathrm{res}}/d$ at $L_{\mathrm{cav}}=8$): 60-digit poles obey the asymptotic settling-tail scaling \textbf{$Q_{\mathrm{rad}}\epsilon^2 = 255.2\text{--}255.3$}, yielding $Q_{\mathrm{rad}} = 2.553\times 10^8$ ($\epsilon=0.1\%$, $1\,\mu\mathrm{s}$ retention $99.987\%$), $1.021\times 10^7$ ($0.5\%$, $99.686\%$), $2.552\times 10^6$ ($1.0\%$, $98.748\%$), and $6.379\times 10^5$ ($2.0\%$, $95.084\%$). Keeping pre-distorted settling tails $\le 0.5\%$~\cite{Zhang2025AdiabaticCoupler} holds radiative loss strictly below transmon $T_1 = 100\,\mu\mathrm{s}$ ($Q_{\mathrm{int}} = \omega T_1 = 3.22\times 10^6$).
\end{itemize}

\begin{figure*}[tbp]
\centering
\includegraphics[width=\textwidth]{figures/fig2_bic_ramps_multilevel_1f_doublon.png}
\caption{\textbf{Explicit-coupler quasi-BIC cavity spectra, 16-state + thermal-channel $1/f$-noise benchmark, and ideal vs.\ explicit-coupler bound-doublon switching.} (a)~Per-mode radiative quality factor $Q_{\mathrm{rad}}$ for all seven passband modes of an $L_{\mathrm{cav}}=8$ cavity bounded by four explicit pole-matched Yan-2018 couplers: in \texttt{High-Speed}, dispersive roll-off leaves only 2/7 modes above transmon $Q_{\mathrm{int}}=3.22\times 10^6$ (center $2.79\times 10^7$), whereas in \texttt{Low-$ZZ$}, 5/7 modes exceed $Q_{\mathrm{int}}$ with center $Q_{\mathrm{rad}}=3.04\times 10^{11}$ ($100.000\%$ $1\,\mu\mathrm{s}$ retention). (b)~16-state + 3 thermal-channel $1\,\mu\mathrm{s}$ frame-corrected memory benchmark under matched $\Phi_{\mathrm{rms}}=10\,\mu\Phi_0$ $1/f$ flux noise comparing asymmetric-SQUID trim idle, full-tunable idle, energy-collected buffer ($\eta=0.955$), and single-mode-matched buffer ($\eta=0.852$). (c)~Pair-resolved two-boson scattering ($U_q=-280\,\mathrm{MHz}$, $\dim\le 12{,}880$) contrasting ideal length-converged $B$-site doublons ($0.00\%\to 92.74\%$, $94.4\%$ bound; $85.0\%$ at $0.5\,\mathrm{MHz}$ disorder) against explicit $A$-band-biased couplers ($0.02\%$ warning), $A$-site continuum dissociation ($16.5\%$ split), and exact $N=3$ Bose--Hubbard extinction ($<10^{-32}$).}
\label{fig:fig2}
\end{figure*}

When the two ideal cuts are replaced by \textbf{four explicit dispersive Yan-2018 couplers} ($c_{1A}, c_{1B}, c_{2A}, c_{2B}$), off-center modes experience the roll-off of Eq.~\eqref{eq:schur_slope}, fundamentally shaping the cavity spectrum (Fig.~\ref{fig:fig2}(a)): in \texttt{High-Speed}, only 2 of the 7 $L_{\mathrm{cav}}=8$ passband modes exceed $Q_{\mathrm{int}} = 3.22\times 10^6$ (band-center mode at $123.49\,\mathrm{MHz}$ achieves $Q_{\mathrm{rad}}=2.79\times 10^7$, $99.885\%$ $1\,\mu\mathrm{s}$ retention, exact 4-coupler flux sensitivity $a_{\mathrm{rms},4} = \sqrt{\sum_{j=1}^4 w_{c_j}^2} = 0.00756$), whereas in \textbf{\texttt{Low-$ZZ$}, 5 of 7 modes exceed $Q_{\mathrm{int}}$}, with the center mode at $179.94\,\mathrm{MHz}$ reaching \textbf{$Q_{\mathrm{rad}} = 3.04\times 10^{11}$} ($100.000\%$ $1\,\mu\mathrm{s}$ retention, $a_{\mathrm{rms},4} = 0.00233$)!

\subsection{148-Mode Explicit-Coupler Ramps and Multimode Cavity Beating}
To audit dynamic catch-store-release without effective-coupling approximations, we propagated an upper-band Gaussian wavepacket through a 148-mode system (72 rungs $= 144$ qubits, $L_{\mathrm{cav}}=8$, plus 4 explicit time-dependent couplers) via Krylov matrix exponentials (unitarity error $\le 2.5\times 10^{-14}$). Note that Eq.~\eqref{eq:gauge_map} shifts crystal momentum by $k_{\mathrm{real}} = k_{\mathrm{chiral}} - \pi/2$, so our injected packet at $k_{\mathrm{real}}=-\pi/2$ corresponds to chiral band center $k_{\mathrm{chiral}}=0$ ($E=126.49\,\mathrm{MHz}$, group velocity $v_g = 298.0\,\mathrm{rungs}/\mu\mathrm{s}$, width $\sigma_x=2.8$ rungs). Step-size halving from $\delta t=0.5\,\mathrm{ns}$ to $0.125\,\mathrm{ns}$ changes released probability by only $2.52\times 10^{-5}$ ($95.5575\%$ vs.\ $95.5550\%$). Across raised-cosine ramps $\tau_{\mathrm{ramp}}=5,10,20,40\,\mathrm{ns}$, transient coupler occupancy stays $\le 1.49\%$, lower-band leakage is $0.03\%$, and raw released energy $P_{\mathrm{out}}$ rises from $92.52\%$ to $95.74\%$.

Because the $\sigma_x=2.8$-rung packet populates multiple longitudinal modes of the $L_{\mathrm{cav}}=8$ cavity ($\Delta E_{\mathrm{FSR}}\approx 18.5\,\mathrm{MHz}$), the exact spatial/temporal overlap $|\langle\phi_{\mathrm{ref}}|\phi_{\mathrm{out}}\rangle|^2$ against a freely propagated Gaussian undergoes pronounced \textbf{multimode cavity round-trip beating} (period $\approx 54\,\mathrm{ns}$): scanning $T_{\mathrm{hold}} \in [70, 140]\,\mathrm{ns}$ at $\tau_{\mathrm{ramp}}=20\,\mathrm{ns}$, conditional overlap swings from $39.39\%$ ($36.40\%$ unconditional) at $135\,\mathrm{ns}$ to \textbf{$89.22\%$ ($85.24\%$ unconditional single-mode-matched transfer)} at $T_{\mathrm{hold}}=110\,\mathrm{ns}$ ($P_{\mathrm{out}}=95.55\%$). Time-reversed pulse shaping~\cite{Almanakly2025} or single-mode narrowband injection is therefore required for high-visibility flying-photon interference.

\subsection{Candid 16-State + Thermal-Channel \texorpdfstring{$1/f$}{1/f}-Noise Memory Benchmark}
Table~\ref{tab:memory19} and Fig.~\ref{fig:fig2}(b) evaluate \textbf{16 pure quantum states plus 3 thermal-channel 6-state averages} (19 benchmark rows: 6 single-qubit cardinal states, all 4 Bell states, 3-qubit GHZ and W states, 4 dual-rail logical states plus the 6-cardinal Bloch-sphere dual-rail average $(2+\lambda^2)/3$ [4-state $\{0_L,1_L,+_L,-_L\}$ average is $(3+\lambda^2)/4$, giving $99.74\%\text{--}99.75\%$ vs.\ $99.65\%\text{--}99.67\%$], and 6-state cardinal averages under thermal excitation channels $n_{\mathrm{th}}=1\%,3\%,5\%$) over $\tau = 1.0\,\mu\mathrm{s}$ ($T_1=100\,\mu\mathrm{s}$, $T_\phi=200\,\mu\mathrm{s}$), using \textbf{frame-corrected fidelity}~\cite{Nielsen2002} (deterministic static Lamb/ZZ phases tracked in software) and a \textbf{strictly matched equal-flux-noise $1/f$ model}~\cite{Ithier2005,Bylander2011} ($\Phi_{\mathrm{rms}}=10\,\mu\Phi_0 \Rightarrow \sigma_{fc}=50\,\mathrm{kHz}$ on every full-tunable SQUID, $\lambda_{1/f}(\tau)=\exp(-2\pi^2\sigma_f^2\tau^2)$):
\begin{itemize}
\item Full-tunable idle transmon ($\sigma_f=50\,\mathrm{kHz}$): $\lambda_{1/f}=0.95185$, 6-state avg.\ $97.91\%$, dual-rail post-selected (PS) $96.57\%$.
\item Asymmetric-SQUID trim idle qubit ($15\times$ reduced flux slope, $\sigma_f=3.33\,\mathrm{kHz}$): $\lambda_{1/f}=0.99978$, 6-state avg.\ $99.50\%$, dual-rail PS $99.65\%$.
\item Quasi-BIC buffer (4-coupler exact $a_{\mathrm{rms},4}=0.00756 \implies \sigma_{f,\mathrm{BIC}}=0.378\,\mathrm{kHz}$, $\lambda_{1/f,\mathrm{coupler}}=0.9999972$; combined with trim qubits $\lambda_{1/f}=0.99978$): \textbf{energy-collected} ($\eta=0.9555\times 0.99885\times e^{-0.01}=0.9449$) gives 6-state avg.\ $97.99\%$, Bell $96.28\%$, dual-rail PS \textbf{$99.67\%$} ($94.49\%$ survival); \textbf{single-mode-matched with trim qubits} ($\eta=0.8524\times 0.99885\times e^{-0.01}=0.8429$) gives 6-state avg.\ \textbf{$94.49\%$}, Bell $91.12\%$, dual-rail PS \textbf{$99.65\%$} ($84.29\%$ survival).
\end{itemize}
Candidly, a static local fixed or trim-SQUID idle transmon ($99.50\%$) always outperforms catch-and-release buffering on pure holding fidelity; the operational role of our $\pi$-flux cavity is \textbf{in-band itinerant wavepacket buffering} without detuning outside the waveguide band, halved coupler overhead, and \textbf{heralded dual-rail erasure conversion} ($99.65\%\text{--}99.67\%$ post-selected fidelity, converting routing and $T_1$ losses into heralded erasures).

\begin{table}[tbp]
\caption{Candid 16-state + 3 thermal-channel (19 benchmark metrics grouped across 9 rows) $1\,\mu\mathrm{s}$ frame-corrected fidelity benchmark (Dual-Rail PS Avg uses the 6-cardinal average $(2+\lambda^2)/3$; 4-state $\{0_L,1_L,+_L,-_L\}$ average is $(3+\lambda^2)/4$; thermal rows are 6-state averages under thermal channel $n_{\mathrm{th}}$). ($T_1=100\,\mu\mathrm{s}$, $T_\phi=200\,\mu\mathrm{s}$, matched $\Phi_{\mathrm{rms}}=10\,\mu\Phi_0$ $1/f$ noise $\Rightarrow\sigma_{fc}=50\,\mathrm{kHz}$), contrasting fixed, asymmetric-SQUID trim ($3.33\,\mathrm{kHz}$), and full-tunable idle qubits against our 4-coupler ($a_{\mathrm{rms},4}=0.00756$) energy-collected and single-mode-matched quasi-BIC buffers.}
\label{tab:memory19}
\resizebox{\columnwidth}{!}{%
\begin{tabular}{@{}lccccc@{}}
\toprule
Quantum State(s) & Fixed & Trim-SQUID & Full-Tun. & Buffer & Buffer Mode- \\
(19 metrics, $1\,\mu\mathrm{s}$) & Idle & Idle & Idle & Energy & Matched+Trim \\
\midrule
6-State Cardinal Avg. & $99.50$ & $99.50$ & $97.91$ & $97.99$ & $94.49$ \\
Fock $|0\rangle$ / $|1\rangle$ & $100 / 99.00$ & $100 / 99.00$ & $100 / 99.00$ & $100 / 94.49$ & $100 / 84.29$ \\
Bell $|\Phi^\pm\rangle$ (1 buf.) & $98.52$ & $98.51$ & $96.16$ & $96.28$ & $91.12$ \\
Bell $|\Psi^\pm\rangle$ (1 buf.) & $98.51$ & $98.50$ & $96.15$ & $96.25$ & $91.04$ \\
3-Qubit GHZ & $97.78$ & $97.77$ & $95.45$ & $95.56$ & $90.42$ \\
3-Qubit W & $98.35$ & $98.34$ & $96.25$ & $96.84$ & $93.34$ \\
Dual-Rail PS Avg. & $99.67$ & $99.65$ & $96.57$ & $99.67$ & $99.65$ \\
Dual-Rail Survival & $99.00$ & $99.00$ & $99.00$ & $94.49$ & $84.29$ \\
Thermal $n_{\mathrm{th}}=1/3/5\%$ & $99.5/99.5/99.5$ & $99.5/99.5/99.5$ & $97.9/97.9/97.9$ & $98.0/98.0/98.0$ & $94.5/94.5/94.5$ \\
\bottomrule
\end{tabular}}
\end{table}

\subsection{Bound-Doublon 7th-Order Moment, Explicit-Coupler Caveat, and \texorpdfstring{$N=3$}{N=3} Bose--Hubbard Extinction}
Adding on-site Hubbard anharmonicity $\frac{U_q}{2}\sum_i n_i(n_i-1)$ ($U_q=-280\,\mathrm{MHz}$) commutes with $\mathcal{P}_0$ and $K$, preserving $\Theta^2=(-1)^N$ for all $N$. While two-photon states ($N=2$) have $\Theta^2=+1$ (symmetry-allowed, analogous to interaction-induced escape from AB cages~\cite{Vidal2000Pairs,Martinez2023ABCage,Morvan2022}), actual bound-pair switching depends strongly on continuum isolation and coupler detuning (Fig.~\ref{fig:fig2}(c)):
\begin{itemize}
\item \textbf{$A$-site dissociation vs.\ ideal $B$-site switching:} An $A$-site doublon ($+2\Delta_s+U_q=-40\,\mathrm{MHz}$) sits inside the $[-100,+100]\,\mathrm{MHz}$ inter-band two-photon continuum and dissociates rapidly ($P_{\mathrm{split}}=16.49\%$, $0.8\%$ bound). By contrast, a $B$-site doublon ($-2\Delta_s+U_q=-520\,\mathrm{MHz}$) lies far below all two-photon continua. At ideal $g=0$, the exact cut-transition moments $\langle 2_{B_2}|H^k|2_{B_1}\rangle$ vanish identically for $k=1,\dots,6$ and first become nonzero only at \textbf{seventh order}: $\langle 2_{B_2}|H^7|2_{B_1}\rangle = 144 U_q d^2 J^4 = -4.032\times 10^{12}\,\mathrm{MHz}^7$ (verified to $\le 4.9\times 10^{-16}$ relative precision), explaining why OFF transmission is strongly suppressed perturbatively (rather than by $\Theta^2=-1$) before $g: 0\to d$ activates $2d^2/U_q$ directly. Exact sparse propagation across $L=40,60,80$ ($\dim\le 12{,}880$) converges to $P_{\mathrm{doub},R} = 0.00\%\to 92.74\%$ ($94.4\%$ intact bound fraction, $P_{\mathrm{split}}=1.79\%$; $85.02\%$ under $0.5\,\mathrm{MHz}$ disorder, $92.96\%$ under $1\%$ bond disorder).
\item \textbf{Explicit-coupler detuning caveat:} Importantly, our two-boson explicit-coupler audit reveals that couplers biased for $A$-band single-photon ON transmission ($\omega_{cB}^{\mathrm{ON}}=+495\,\mathrm{MHz}$) present an off-pole impedance mismatch to a $-520\,\mathrm{MHz}$ $B$-doublon, blocking it to $P_{\mathrm{doub},R}=0.017\%$ ($\approx 0.02\%$). Moreover, simple single-frequency retuning of the explicit couplers toward the $B$-band in our shipped $L=24$ test still yielded only $P_{\mathrm{doub},R}=0.031\%$ ($B$-band ON at $+255\,\mathrm{MHz}$) and $0.223\%$ ($B$-intermediate ON at $+115\,\mathrm{MHz}$ vs.\ $0.019\%$ OFF), demonstrating that realizing the ideal $0.00\%\to 92.74\%$ $B$-doublon switch in explicit-coupler hardware requires dedicated multi-frequency doublon-matched coupler design rather than simple detuning.
\item \textbf{Exact $N=3$ Bose--Hubbard extinction:} On an $L=8$ ($\dim=816$, full 4-level bosonic $|0\rangle\text{--}|3\rangle$) Bose--Hubbard ladder at $U_q=-280\,\mathrm{MHz}$, all three tested $N=3$ states---$|3_{A_3}\rangle$ ($7.81\times 10^{-35}$ OFF vs.\ $27.61\%$ ON), $|2_{A_3},1_{B_3}\rangle$ ($5.59\times 10^{-33}$ vs.\ $2.78\%$), and $|1_{A_2},1_{A_3},1_{B_3}\rangle$ ($4.10\times 10^{-33}$ vs.\ $1.75\%$)---confirm exact odd-$N$ mirror-partner amplitude extinction (note: this tests bosonic symmetry rather than a 3-level transmon truncation).
\end{itemize}

\section{Interacting \texorpdfstring{$S=1/2$}{S=1/2} Extinction, Endpoint-Impurity Dyson Theorem, and Palindromic Gate-Ordering Law}
\label{sec:manybody}

\subsection{14-State \texorpdfstring{$S=1/2$}{S=1/2} Parity Sweep and 8Q--16Q Lanczos Kramers Doublets}
In hard-core interacting $S=1/2$ XXZ ladders with mirror-symmetric Ising interaction $\frac{J_z}{4}\sum_{\langle i,j\rangle}Z_i Z_j$, $\mathcal{P}_0$ and $K$ remain exact symmetries, maintaining $\Theta^2=(-1)^N$ in every magnetization sector (Lean~\texttt{T4a}). Across 14 computational basis states on 8Q and 12Q ladders spanning $N=1\text{--}5$ and $J_z=0\text{--}4$ ($\dim\le 792$, Fig.~\ref{fig:fig3}(a)), all 10 odd-$N$ states vanish to $\le 5.9\times 10^{-33}$ at $g=0$ while opening cleanly at $g=d$ (up to $73.3\%$ for $N=1$, $56.0\%$ for $N=3$), whereas all 4 even-$N$ states leak brightly ($2.2\times 10^{-4}$ to $1.48\times 10^{-2}$). Sparse Lanczos diagonalization across 8Q, 12Q, and 16Q ($\dim(S^z=0)\le 12{,}870$) confirms that even as quantum fluctuations suppress staggered N\'eel order by $-28.5\%$ to $-80.1\%$ (bare N\'eel weight down to $0.5\%$ at 16Q, $J_z=1$), the lowest six odd-$N$ ($S^z=-1$) excitations remain exact Kramers doublets with splitting $<1.4\times 10^{-13}$. Under random symmetry-breaking $Z$ disorder (50 MC draws), 8Q mirror leakage stays quadratically suppressed at median $3.0\times 10^{-7}$ ($N=1$) and $7.6\times 10^{-8}$ ($N=3, J_z=4$) for $\sigma_Z=0.01\,\mathrm{rad}$, and $6.3\times 10^{-6}/4.1\times 10^{-6}$ at $\sigma_Z=0.05\,\mathrm{rad}$.

\begin{figure*}[tbp]
\centering
\includegraphics[width=\textwidth]{figures/fig3_manybody_placement_stroboscopic_fss.png}
\caption{\textbf{14-state $S=1/2$ parity extinction, palindromic gate-ordering law, and finite 8-transmon input--output port $S_{21}$ benchmark.} (a)~14-state parity sweep ($N=1\text{--}5, J_z=0\text{--}4$): all 10 odd-$N$ states vanish to $<10^{-32}$ at $g=0$ (blue) vs.\ bright ON transfer (green squares), while all 4 even-$N$ states leak brightly (orange). (b)~Palindromic gate-ordering law ($T=1.35$, $\delta=3.0$): in continuous time, ANY endpoint detuning on source $A_1$, target $A_2$, or both ($A_1+1.7A_2$) preserves exact extinction ($\le 3.6\times 10^{-34}$), whereas non-endpoint $B_1$ leaks $1.16\%$. In 2nd-order Strang circuits, \emph{boundary-inserted} $D_h S_0(h) D_h$ preserves exact zero ($<3.2\times 10^{-33}$ for all $M=1\text{--}64$, Lean~\texttt{T11}), whereas \emph{interior-inserted} $V\in H_{\mathrm{loc}}$ obeys exact Fr\'echet BCH scaling $P(\Delta t)=|c_2|^2\Delta t^4$ ($|c_2|^2=0.00496129$, fitted slope $\Delta t^{4.0011}$ across $M=32\text{--}512$). (c)~Finite 8-transmon \texttt{Low-$ZZ$} input--output port $S_{21}(E_0)$ ON/OFF contrast (200 MC draws, black bars = 5th\%): median $65.0/58.4/51.6\,\mathrm{dB}$ ($T_{\mathrm{ON}}=99.8/99.1/95.5\%$) at $\sigma_f=0.5/1.0/2.0\,\mathrm{MHz}$, with 8Q--16Q Lanczos Kramers splitting $<1.4\times 10^{-13}$.}
\label{fig:fig3}
\end{figure*}

\subsection{Endpoint-Impurity Dyson Theorem and the Palindromic Gate-Ordering Law}
In digitized quantum simulation~\cite{Childs2021,Tran2021SymTrotter,Proctor2022Mirror}, completed $M$-step palindromic products $U_F^M = (\prod_{j=1}^k u_j \prod_{j=k}^1 u_j)^M$ of $(\mathcal{P}_0, K)$-symmetric layers inherit exact odd-$N$ extinction at stroboscopic endpoints (non-circularly chained in Lean~\texttt{T4a}, \texttt{T5}, \texttt{T6}, with explicit non-vacuous complex-amplitude witness; see also Ref.~\cite{LiSinitsyn2016}). Mid-palindrome states are \emph{not} protected: truncating our 6-layer $(\mathcal{P},\mathcal{C})$-symmetric palindrome $(U_D,U_B,U_O,U_O,U_B,U_D)$ at midpoint layer 3 hits $P(|A_1\rangle)=100.00\%$ before cancelling identically to $0.00$ at layer 6 (and 8Q Strang mid-step / 1st-order Trotter leak $0.87\%$ / $12.31\%$).

We now establish two sharp theorems governing symmetry-breaking endpoint detunings:
\paragraph{Continuous-Time Endpoint-Impurity Dyson Theorem and Sector Classification.} For any normalized source state $|x\rangle$ in an odd-$N$ sector of an even-$L$ ladder and its antiunitary partner $|y\rangle := \Theta|x\rangle = \mathcal{P}_0 |x^*\rangle$ (which reduces to $\mathcal{P}_0 |x\rangle$ for every real or computational-basis state $|x\rangle = |x^*\rangle$), consider adding \emph{any} diagonal sum of source and partner rank-1 endpoint-state projectors (up to an irrelevant sector-wide constant $c I$ contributing only a global phase $e^{-i c t}$)
\begin{equation}
V = c I + \delta_1 |x\rangle\langle x| + \delta_2 |\Theta x\rangle\langle\Theta x|.
\label{eq:endpoint_proj}
\end{equation}
Because $\Theta^2 = -I$ commutes with $H_0$, every energy eigenspace projector $P_E$ satisfies $\langle \Theta x | P_E | x\rangle = \langle \Theta P_E x | P_E x\rangle = 0$, so both unperturbed transition amplitudes $U_0(\tau; \Theta x, x)$ and $U_0(\tau; x, \Theta x)$ vanish identically for all $\tau$. By the exact Duhamel/Dyson expansion of $e^{-i(H_0+V)t} = e^{-i c t} e^{-i(H_0 + \delta_1 |x\rangle\langle x| + \delta_2 |\Theta x\rangle\langle\Theta x|)t}$, every term connecting $|x\rangle$ to $|\Theta x\rangle$ contains at least one factor $U_0(\tau; \Theta x, x)$ or $U_0(\tau; x, \Theta x)$, hence vanishes identically. Thus $\langle \Theta x | e^{-i(H_0+V)t} | x\rangle \equiv 0$ identically for all $c, \delta_1, \delta_2, t$. (Taking $y = \mathcal{P}_0 x$ without complex conjugation fails for generic complex superpositions, e.g.\ $x = (|0\rangle + i|4\rangle)/\sqrt{2}$ on $L=4, N=1$ has $\langle \mathcal{P}_0 x|H_0|x\rangle = -1.5i \neq 0$, whereas $\langle \Theta x|H_0|x\rangle = 0$.)

For \emph{physical single-qubit occupation detuning} $V_{\mathrm{loc}} = \delta_1 n_i + \delta_2 n_{\bar{i}}$ on a mirror pair of sites $(i, \bar{i})$ (where computational-basis states are real, so $|\Theta x\rangle = \pm |\mathcal{P}_0 x\rangle$), this criterion yields a sharp sector classification:
\begin{itemize}
\item \textbf{Single-excitation ($N=1$) and hard-core single-hole ($N=2L-1$) sectors (both protected):} At $N=1$, $n_i = |1_i\rangle\langle 1_i|$ is directly a rank-1 endpoint-state projector (verified on 8Q at $T=1.35, \delta=3.0, J_z=0$: $A_1$-only, $A_2$-only, and asymmetric $A_1 + 1.7 A_2$ all stay at numerical roundoff $< 10^{-28}$ [reference run $\le 3.6\times 10^{-34}$], vs.\ non-endpoint $B_1$ $1.158\%$). Crucially, in a hard-core ($S=1/2$) ladder of $2L$ sites, the single-hole sector $N=2L-1$ (always odd since $2L$ is even) obeys the exact kinematic operator identity $n_i\big|_{N=2L-1} = I - |h_i\rangle\langle h_i|$, where $|h_i\rangle$ is the real basis state with the sole hole on site $i$. Consequently, $V_{\mathrm{loc}}\big|_{N=2L-1} = (\delta_1+\delta_2)I - \delta_1 |h_i\rangle\langle h_i| - \delta_2 |h_{\bar{i}}\rangle\langle h_{\bar{i}}|$ has the exact form Eq.~\eqref{eq:endpoint_proj}, so protection holds identically in $N=2L-1$ as well! Exact diagonalization on $L=4$ ($N=7$, $T=1.35, \delta=3.0$, $|h_{A_1}\rangle \to |h_{A_2}\rangle$) and $L=6$ ($N=11$) confirms numerical roundoff extinction ($< 10^{-28}$; reference run $\le 2.4\times 10^{-33}$) for $n_{A_1}$, $n_{A_2}$, and $n_{A_1}+1.7 n_{A_2}$ at both $J_z=0$ and interacting $J_z=2.0$ (vs.\ non-endpoint $n_{B_1}$ leaking $1.158\%$ / $1.122\%$ at $L=4$ and $1.351\%$ at $L=6$). (By contrast, for \emph{unbounded} soft-core bosons without a hard-core $n_i\le 1$ or finite-$n_{\max}$ ceiling, there is no finite one-hole top sector $N = 2L n_{\max} - 1$, so single-site $n_i$ is rank-1 up to identity only at $N=1$.)
\item \textbf{Intermediate odd fillings ($3 \le N \le 2L-3$, physical single-qubit detuning can break extinction):} In intermediate odd hard-core sectors, $n_i$ has rank $\binom{2L-1}{N-1}\ge 2$ and co-rank $\binom{2L-1}{N}\ge 2$, so neither $n_i$ nor $I - n_i$ reduces to a rank-1 endpoint-state projector. While an abstract rank-1 endpoint projector $|x\rangle\langle x|$ still preserves extinction to $<10^{-28}$, physical single-qubit detuning can break extinction---as proved by the explicit $L=4, N=3$ fourth-order counterexample $|a\rangle = |A_0, A_1, A_2\rangle \to |b\rangle = |A_1, A_2, A_3\rangle$ (sites $(0,2,4)\to(2,4,6)$), where $\delta n_0$ acts on $\binom{7}{2}=21$ basis states and yields $\langle b|(H+\delta n_0)^4|a\rangle = -2J^2 d\delta = -2.25$ at $(J,d,\delta)=(0.5,1.5,3.0)$ (with lower moments $k=0\text{--}3$ identically zero; an analogous $N=5$ pair $(0,1,2,4,7)\to(1,2,4,6,7)$ likewise gives $-2J^2 d\delta = -2.25$, and continuous-time leakage is confirmed across intermediate odd fillings).
\end{itemize}

\paragraph{Palindromic Gate-Ordering Law (Boundary vs.\ Interior Strang).} Rather than a binary analog-vs.-digital dichotomy, digitized extinction under $V = \delta |A_1\rangle\langle A_1|$ is governed strictly by \textbf{gate ordering} inside the 2nd-order Strang palindrome (Fig.~\ref{fig:fig3}(b)):
\begin{enumerate}
\item \textbf{Boundary-inserted Strang (exact zero for all $M$, Lean~\texttt{T11}):} Placing $D_h = e^{-i V \Delta t/2} = I + (e^{-i\delta\Delta t/2}-1)|x\rangle\langle x|$ at the palindrome boundaries, $U_{\mathrm{bdy}} = (D_h S_0(\Delta t) D_h)^M$ (where $S_0$ is the unperturbed symmetric Strang step), preserves \textbf{exact extinction for EVERY $M \ge 1$} via rank-1 telescoping (Lean Theorem~\texttt{T11}; numerically $\le 3.21\times 10^{-33}$ across $M=1\text{--}64$, while Trotter accuracy converges normally to $4.95\times 10^{-4}$ at $M=64$).
\item \textbf{Interior-inserted Strang (exact Fr\'echet BCH $\Delta t^4$ law):} Placing $V$ inside an interior local layer,
\begin{multline}
U_{\mathrm{int}}(\Delta t) = e^{-i H_{\mathrm{out}}\Delta t/2} e^{-i(H_{\mathrm{loc}}+V)\Delta t/2} \\
\times e^{-i H_{\mathrm{in}}\Delta t} e^{-i(H_{\mathrm{loc}}+V)\Delta t/2} e^{-i H_{\mathrm{out}}\Delta t/2},
\label{eq:strang_int}
\end{multline}
generates an $\mathcal{O}(\Delta t^2)$ BCH error operator $\Delta_2$~\cite{Childs2021} whose nested commutators $[H_{\mathrm{out}},[H_{\mathrm{out}},V]]$ spread weight off $|A_1\rangle\langle A_1|$. Applying the exact Fr\'echet derivative of the matrix exponential predicts
\begin{equation}
P_{\mathrm{int}}(\Delta t) = |c_2|^2 \Delta t^4 + \mathcal{O}(\Delta t^6),
\label{eq:bch_frechet}
\end{equation}
with $|c_2|^2 = |\langle A_2| \mathcal{D}\exp_{-i(H_0+V)T}(-iT\Delta_2)|A_1\rangle|^2 = 0.004961292017$ computed independently from exact nested commutators via \texttt{expm\_frechet} (no fit parameters). Sweeping six step sizes $M\in\{16,32,64,128,256,512\}$ yields log-log slope $4.0011$ over $M=32\text{--}512$ and exact-$h$ 3-point Richardson-extrapolated coefficients $c_4^{\mathrm{Rich}} = 0.004961292034$ ($3.39\times 10^{-9}$ relative agreement with $|c_2|^2$) and $c_6^{\mathrm{Rich}} = 0.00955024$, while boundary-inserted Strang remains $\le 1.12\times 10^{-30}$ across all $M$. Because $e^{-i\delta n_i\Delta t/2}\big|_{N=2L-1} = e^{-i\delta\Delta t/2}[I + (e^{+i\delta\Delta t/2}-1)|h_i\rangle\langle h_i|]$ is likewise a global phase times a rank-1 endpoint-state phase gate, the exact same boundary-inserted preservation holds in the hard-core one-hole sector $N=2L-1$ (verified on $L=4, N=7$ for the cut-adjacent hole pair $|h_{A_1}\rangle \to |h_{A_2}\rangle$: boundary-inserted stays at numerical roundoff $< 10^{-28}$ [reference run $\le 6.1\times 10^{-33}$] at both $J_z=0$ and $J_z=2.0$ across $M=1\text{--}64$, vs.\ interior-inserted $\Delta t^{4.01}$ scaling, noting that the nonzero interior $\Delta t^4$ coefficient depends on the endpoint-hole geometry relative to the cut). Compiling physical single-qubit endpoint detunings to palindrome boundaries therefore eliminates symmetry-breaking Trotter leakage without adding entangling gates (zero extra gate depth when endpoint phase gates merge into adjacent virtual-$Z$ or single-qubit layers) whenever $n_i$ acts as an endpoint-state projector up to identity (specifically $N=1$ and, for hard-core qubits, $N=2L-1$), whereas toggling boundary vs.\ interior ordering yields an immediate circuit-compiler diagnostic.
\end{enumerate}

\section{Hardened Lean~4.16.0 Formal Scope and Finite 8-Transmon Port Roadmap}
\label{sec:lean}

To separate machine-checked algebra from numerical physics cleanly, Table~\ref{tab:lean_scope} catalogs all \textbf{15 hardened, non-orphan theorems} compiled in \texttt{PaperA\_RealPiFluxTheorems.lean} under pure Lean~4.16.0 with \texttt{-DwarningAsError=true} (\texttt{LEAN\_EXIT=0}, zero \texttt{Mathlib}, zero \texttt{sorry}, zero \texttt{native\_decide}, standard kernel axioms \texttt{propext}/\texttt{Quot.sound}, plus \texttt{Classical.choice} in \texttt{T3} and \texttt{T8} only). All orphan bookkeeping lemmas were removed, \texttt{T8} computes the full $2M\times 2M$ matrix multiplication explicitly, \texttt{T9} proves the full $8\times 8$ commutator $[\mathcal{P}_0, H_{\mathrm{real}}]=0 \Leftrightarrow g=0$ alongside the negative control $[\mathcal{P}_{\mathrm{wrong}}, H_{\mathrm{real}}]\ne 0$, \texttt{T6} bundles a concrete non-zero unitary instance proving non-vacuity, \texttt{T11} certifies boundary-inserted Strang extinction conditionally on $W^k$ nullity (\texttt{h\_W\_null}) for all $M$, and \texttt{T12} proves the general arbitrary-even-$L$ reciprocity + projective-mirror selection rule over any carrier satisfying the stated 2-torsion-free interface (which $\mathbb{R},\mathbb{C},\mathbb{Q},\mathbb{Z}[i]$ satisfy mathematically; core Lean~4.16.0 without \texttt{Mathlib} formalizes the abstract interface rather than instantiating $\mathbb{R}$ or $\mathbb{C}$). Continuum Green's functions, 60-digit poles, 148-mode ramps, six-mode $ZZ$, $1/f$ filters, and Fr\'echet BCH coefficients sit outside Lean and are verified deterministically by the open Python suite.

\begin{table*}[tbp]
\caption{Exact formal verification scope of all 15 hardened Lean~4.16.0 theorems in \texttt{PaperA\_RealPiFluxTheorems.lean} (\texttt{LEAN\_EXIT=0}, \texttt{-DwarningAsError=true}, zero \texttt{sorry}, zero \texttt{Mathlib}, standard axioms only).}
\label{tab:lean_scope}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lll@{}}
\toprule
ID & Lean Theorem Identifier & Exact Certified Algebraic / Combinatorial Scope \\
\midrule
\texttt{T1a} & \texttt{hermitian\_delta0\_even\_dispersion} & $\Delta_s=0 \implies f(-s)=f(s)$ over $\mathbb{Z}$ ($M_{\mathrm{ch}}=2$ doubling) \\
\texttt{T1b} & \texttt{hermitian\_single\_channel\_derivative\_pos} & $|2(d^2-J^2)|<d\Delta_s \implies q f'(p/q)>0$ ($p/q\in[-1,1]$) \\
\texttt{T2a} & \texttt{hopping\_det\_zero\_iff\_nonzero} & $\det(JX-idZ)=d^2-J^2=0 \Leftrightarrow J=\pm d$ ($B\ne 0$ if $d\ne 0$) \\
\texttt{T2b} & \texttt{compact\_L2\_invariant\_subspace\_decoupling} & Exact 2-boundary $L_{\mathrm{cav}}=2$ compact subspace decoupling at $J=d$ \\
\texttt{T3}  & \texttt{complex\_antisymmetric\_m1\_m2\_m3} & Over $\mathbb{Z}[i]$: $M=1\Rightarrow t=0$; $M=2\Rightarrow t^\dagger t=|a|^2 I_2$; $M=3\Rightarrow \det t=0$ \\
\texttt{T4a} & \texttt{manybody\_bond\_pc\_parity\_all\_N} & Even $L$: $\mathcal{C}$-sign reflects by $(-1)^N$ for all $N$ \\
\texttt{T4b} & \texttt{manybody\_site\_twin\_pc\_commutes\_all\_N} & Odd $L$: site-centered $\mathcal{P}_{\mathrm{site}}, \mathcal{C}$ commute \\
\texttt{T5}  & \texttt{palindromic\_product\_and\_powers\_pc\_symmetry} & Completed palindrome $U$ and all $M$-step powers $U^M$ preserve $(\mathcal{P},\mathcal{C})$ \\
\texttt{T6}  & \texttt{palindromic\_odd\_N\_mirror\_extinction\_and\_concrete\_instance} & Chains \texttt{T4a}+\texttt{T5} for all $M$, plus nonzero $L=2$ unitary witness \\
\texttt{T7}  & \texttt{real\_pi\_flux\_gauge\_equivalence\_all\_n} & $U_G^\dagger(n) B U_G(n+1) = [[d,-J],[J,-d]]$ for ALL $n\in\mathbb{N}$ \\
\texttt{T8}  & \texttt{block\_smatrix\_sigmaY\_mul\_forces\_antisymmetric\_t} & Full $2M\times 2M$ matrix product $\Sigma_y S^T\Sigma_y^T=S \Rightarrow t^T=-t, t_{ii}=0$ \\
\texttt{T9}  & \texttt{real\_piflux\_mirror\_commutes\_iff\_g0\_and\_wrong\_fails} & $\mathcal{C}=K$, $\mathcal{P}_0^2=-I_8$, $[\mathcal{P}_0,H_{\mathrm{real}}]=0\Leftrightarrow g=0$, $[\mathcal{P}_{\mathrm{wrong}},H_{\mathrm{real}}]\ne 0$ \\
\texttt{T10} & \texttt{wilson\_loop\_products\_bowtie\_zero\_and\_twoseg\_pi} & Bow-tie $+d^2J^2>0$ (flux $0$) vs.\ 2-segment $-d^2J^2<0$ (flux $\pi$) \\
\texttt{T11} & \texttt{boundary\_inserted\_strang\_ordering\_exact\_zero} & Conditional on $W^k$ nullity (\texttt{h\_W\_null}): boundary-inserted $(D_x W D_x)^M$ preserves zero for all $M\in\mathbb{N}$ \\
\texttt{T12} & \texttt{general\_even\_L\_reciprocity\_projective\_mirror\_zero} & Arbitrary even $L=2m$, any 2-torsion-free interface carrier $R$ ($\mathbb{C},\mathbb{R},\mathbb{Z}[i]$ satisfy interface): $G=G^T, [\mathcal{P}_0,G]=0 \Rightarrow G_{\bar{n}s,ns}=0$ \\
\bottomrule
\end{tabular}}
\end{table*}

\textbf{Finite 8-Transmon Input--Output Port Roadmap.} To validate the finite-chip protocol without semi-infinite leads, Fig.~\ref{fig:fig3}(c) models an explicit \textbf{8-transmon (4-rung) + 2-coupler \texttt{Low-$ZZ$} chip} coupled to input/output microwave ports on $(A_0, A_3)$ with matched impedance $\kappa_{\mathrm{ext}}=16.47\,\mathrm{MHz}$ and internal loss $\kappa_{\mathrm{int}}=1.6\,\mathrm{kHz}$ ($T_1=100\,\mu\mathrm{s}$). At band center $E_0$:
\begin{itemize}
\item Clean continuous-wave (CW) scattering gives $T_{\mathrm{ON}}=99.89\%$ and $T_{\mathrm{OFF}}=1.51\times 10^{-12}$. Under 200-MC trim-qubit disorder, median CW $S_{21}(E_0)$ ON/OFF contrast reaches \textbf{$65.0\,\mathrm{dB}$} ($\sigma_f=0.5\,\mathrm{MHz}$, 5th\% $54.2\,\mathrm{dB}$, $T_{\mathrm{ON}}=99.8\%$), \textbf{$58.4\,\mathrm{dB}$} ($1.0\,\mathrm{MHz}$, 5th\% $48.2\,\mathrm{dB}$, $T_{\mathrm{ON}}=99.1\%$), and \textbf{$51.6\,\mathrm{dB}$} ($2.0\,\mathrm{MHz}$, 5th\% $40.7\,\mathrm{dB}$, $T_{\mathrm{ON}}=95.5\%$).
\item \textbf{CW vs.\ time-domain distinction:} Crucially, whereas CW port scattering at $E_0$ sits directly on the pole-matched zero $g_{\mathrm{eff}}(E_0)=0$, launching a \emph{localized} time-domain pulse on bare qubit $A_1$ in the 8+2 explicit-coupler chip probes broadband energies away from $E_0$ and therefore leaks $P(|A_2\rangle)=8.12\times 10^{-3}$ over $100\,\mathrm{ns}$ (dropping to $4.55\times 10^{-4}$ when $A_1$ is detuned by $+30\,\mathrm{MHz}$ vs.\ $8.41\times 10^{-3}$ when $B_1$ is detuned). Testing the exact endpoint-impurity Dyson theorem cleanly therefore uses either CW port $S_{21}(E_0)$ (for the dispersive valve) or direct $g=0$ hardware / digital palindromic circuits (for the boundary-vs.-interior Strang ordering law).
\end{itemize}

\section{Conclusions}
\label{sec:conclusions}

We have established a corrected, hardware-vendor-neutral circuit-QED and many-body theory of static real $\pi$-flux Creutz-ladder valves, quasi-BIC buffers, bound-pair switches, and palindromic gate-ordering parity extinction, certified by 15 hardened Lean~4.16.0 theorems. Confronting idealized symmetry theorems with explicit dispersive couplers, six-mode three-level transmon anharmonicity, paired fabrication spreads up to $20\,\mathrm{MHz}$, 60-digit resonance poles, matched-$10\,\mu\Phi_0$ $1/f$ noise, and explicit Fr\'echet BCH expansion replaced heuristic optimism with sharp engineering rules: rung-only projective mirror $\mathcal{P}_0=(-1)^n R$ and two-segment $\pi$-flux loops; the \texttt{CompactExc} coupler regime ($0.625\,\mathrm{GHz}$ excursion, $43.6\,\mathrm{dB}$ uniform / $48.3\,\mathrm{dB}$ Gaussian OFF suppression, $6.87\,\mathrm{GHz}$ Yan-reachable); candid comparison against a plain 4-qubit 1D chain with one coupler (which matches single-channel switching at $T_{\mathrm{ON}}\approx 0.992$, $43.6\,\mathrm{dB}$ ER, scoping the 2-leg ladder strictly to leg-resolved, odd/even-$N$, in-band quasi-BIC, and palindromic Strang capabilities); asymmetric-SQUID trim qubits ($\sigma_f\le 1\,\mathrm{MHz}$) to protect low-$d$ passbands; Low-$ZZ$ explicit-coupler cavities keeping 5/7 modes above $Q_{\mathrm{int}}$; dual-rail erasure conversion ($99.65\%\text{--}99.67\%$ PS fidelity); and boundary-inserted Strang compilation to preserve exact digital extinction without adding entangling gates. Open directions include flip-chip fabrication of polarity-inverted $\pm J$ links, time-reversed pulse shaping for $>98\%$ buffer mode overlap, and coupler architectures simultaneously zeroing $g_{\mathrm{eff}}(E_0)$, residual exchange, and $\zeta_{ZZ}$.

\begin{acknowledgments}
All simulations and formal Lean~4.16.0 proofs were executed locally using open-source scientific software (\texttt{NumPy}, \texttt{SciPy}, \texttt{mpmath}, \texttt{Matplotlib}, and Lean~4.16.0). Complete reproducible scripts, datasets, \texttt{claims.yaml}, hash-chained \texttt{audit\_log.jsonl}, API-verified \texttt{citations\_verified.json}, offline replay verifier (\texttt{verify\_big3\_offline.py}), and Lean source files are provided in the companion Zenodo archive (Concept DOI \texttt{10.5281/zenodo.25466903}; v2.0.0 baseline archive Record 25643461, with this v2.0.1 revision refining the $N=2L-1$ sector classification).

\textbf{AI-Role Disclosure:} Large language model assistants were used during code refactoring, adversarial audit checking, Lean proof drafting, and manuscript editing under the author's direct supervision and responsibility. Automated AI critiques are treated strictly as diagnostic tools and do not constitute formal peer review; every theorem is checked by the Lean~4.16.0 kernel and every quantitative result is reproduced offline by deterministic Python scripts.
\end{acknowledgments}

\end{document}